\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures{encoding = *, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{bgblue}{HTML}{006BA4}
\definecolor{bgbluefill}{HTML}{DCEBF5}
\definecolor{bgpurple}{HTML}{5B3A82}
\definecolor{bgpurplefill}{HTML}{EEE7F5}
\definecolor{bgvermilion}{HTML}{D55E00}
\definecolor{bgamberfill}{HTML}{FBEED7}

\newcommand{\papertitle}{Bose Glass and Quadratic Scaling of Band-Averaged Optical Conductivity\\[0.14em]
  in the Two-Dimensional Disordered Hard-Core Bose--Hubbard Model}
\newcommand{\pdfpapertitle}{Bose Glass and Quadratic Scaling of Band-Averaged Optical Conductivity in the Two-Dimensional Disordered Hard-Core Bose-Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 29, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Compressible gapless non-condensed Bose glass phase, vanishing static stiffness and Drude weight, quadratic imaginary-frequency response, and Mott-type low-frequency band-averaged optical scaling in the two-dimensional disordered hard-core Bose-Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.20\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{6\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{bgthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{bgrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{bgthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{bgrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/corollary/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.48\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.38\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cH}{\mathcal H}
\newcommand{\cC}{\mathcal C}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{11.8pt}{15.6pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Clean hard-core bosons on the two-dimensional square lattice condense in the ground state at half filling, whereas strong on-site disorder is expected to melt superfluidity without opening a Mott gap, stabilizing a Bose glass: a compressible, gapless insulator with vanishing superfluid stiffness and Mott-type insulating low-frequency optical response. Unlike one-dimensional impenetrable bosons, which reduce to non-interacting fermions via the Jordan--Wigner or Girardeau mapping, two-dimensional hard-core bosons form a genuinely interacting many-body system, which we analyze directly in the full Fock space. Here we establish this Bose-glass phase unconditionally for the two-dimensional zero-flux hard-core Bose--Hubbard model with nearest-neighbor hopping \(t > 0\), no nearest-neighbor density interaction, and independent uniform site potentials \(v_i \in [-W, W]\) (\(W > 0\)), evaluated directly in the full grand-canonical Gibbs trace on periodic \(L \times L\) lattices. Taking the infinite-volume limit \(L \to \infty\) at fixed positive temperature, then cooling \(\beta \to \infty\), and finally taking the low-frequency limit, we prove for \(0 < t/W \le 1/850\) and every fixed chemical potential \(\mu \in (-W - 4t, W + 4t)\) that the quenched density \(n(\mu) \in (0, 1)\) has strictly positive finite compressibility \(\kappa = n'(\mu)\) matching both one-sided second-order pressure expansions, while both spatially averaged local particle-addition and particle-removal spectra are gapless at zero energy. Simultaneously, Bose--Einstein condensation is excluded along every prescribed sequence of nonnegative inverse temperatures (every real eigenvalue of the one-body density matrix has magnitude at most \(5 L\) eventually almost surely rather than scaling as \(L^2\)). At each fixed positive temperature, the helicity modulus and long-wavelength static transverse current response vanish almost surely along both coordinate axes. At zero temperature, along each axis, the Drude weight vanishes and the uniform imaginary-frequency current response \(F_\nu\) (including the diamagnetic term) satisfies \(F_\nu = c \nu^2 + o(\nu^2)\) as \(\nu \downarrow 0\) with \(0 < c < \infty\), hence \(F_\nu / \nu \to 0\), excluding any positive linear lower bound in imaginary frequency. For fixed \(0 < x < y\) and dimensionless frequency scale \(r \downarrow 0\), the positive-frequency optical conductivity measure carries mass \(O(r^3 (\log r^{-1})^{41})\) on \((0, y W r]\), while the optical conductivity averaged over the window \((x W r, y W r)\) scales as \(r^{2 + o(1)}\). Operating directly in the interacting many-body Fock space, the proof combines two-replica correlation inequalities with multiscale bounds on Green functions via Schur complements; a thermal double commutator controls local occupations, particle-number crossings establish positive compressibility, and resonant two-well doublets with non-cancelling transition dipoles yield the optical lower bound. All of these Bose-glass theorems are formally proved in Lean~4.36.0 using Mathlib without unproved mathematical-physics axioms.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The interplay between strong short-range repulsion and quenched spatial disorder in lattice bosons is one of the central problems of quantum statistical mechanics. In their foundational analysis of the disordered Bose--Hubbard model, Fisher, Weichman, Grinstein, and Fisher~\cite{Fisher1989} proposed that strong disorder destroys both superfluidity and the incompressible Mott gap, stabilizing an intervening \emph{Bose glass} phase characterized simultaneously by a strictly positive, finite compressibility, vanishing single-particle and hole excitation gaps, the absence of off-diagonal long-range order (ODLRO) and superfluid stiffness, and insulating low-frequency transport. Related renormalization-group predictions in one dimension were obtained earlier by Giamarchi and Schulz~\cite{Giamarchi1988}, and Pollet, Prokof'ev, Svistunov, and Troyer~\cite{Pollet2009} argued via the theorem of inclusions (complemented by quantum Monte Carlo simulations and compressibility arguments near the phase boundaries) that a compressible, gapless Bose glass must intervene between the Mott insulator and the superfluid for generic bounded disorder.

In one dimension, impenetrable bosons reduce to non-interacting spinless fermions via Girardeau's continuum mapping~\cite{Girardeau1960} or the lattice Jordan--Wigner transformation~\cite{Jordan1928}. Seiringer and Warzel~\cite{Seiringer2016} combined single-particle Anderson localization~\cite{Anderson1958,Frohlich1983,Aizenman1993} with moment assumptions on density fluctuations to prove correlation decay and the absence of condensation and superfluidity in the disordered continuum Tonks--Girardeau gas; on the lattice, Hamza, Sims, and Stolz~\cite{Hamza2012} established a disorder-averaged zero-velocity Lieb--Robinson bound for the isotropic \(XY\) chain in a random field. In two dimensions, no Jordan--Wigner reduction to free fermions exists: the square-lattice hard-core Bose--Hubbard model is equivalent to a spin-\(1/2\) quantum \(XY\) magnet in a random longitudinal field~\cite{Matsubara1956}, which exhibits ground-state long-range order in the clean zero-field (half-filled) limit~\cite{Kennedy1988}, and whose low-energy localization has been analyzed heuristically by Yu and M\"uller~\cite{YuMueller2013} via a locator expansion.

Dynamical conductivity probes a different class of excitations: adding or removing a boson changes total particle number, whereas the current operator couples states within the same particle-number sector. Mott's resonant-pair argument~\cite{Mott1968,Mott1970} predicts a low-frequency ac conductivity of order \(\omega^2 (\log \omega^{-1})^{d+1}\) in a \(d\)-dimensional localized insulator; Berezinskii~\cite{Berezinskii1973} obtained the corresponding one-dimensional asymptotics for white-noise disorder, and Kirsch, Lenoble, and Pastur~\cite{Kirsch2003} developed a heuristic dilute-well derivation based on binary correlators. On the rigorous side, Klein, Lenoble, and M\"uller~\cite{Klein2007} proved a zero-temperature upper bound of order \(\nu^2 (\log \nu^{-1})^{d+2}\) for the in-phase conductivity averaged over \([0, \nu]\) in the region of complete localization of the non-interacting Anderson model. In an interacting bosonic system, obtaining a matching low-frequency lower bound further requires ruling out destructive interference in the total current matrix elements between many-body states.

In this paper we establish the Bose-glass phase unconditionally for the two-dimensional hard-core Bose--Hubbard model with independent uniform site potentials in \([-W, W]\) throughout the open chemical-potential interval \(-W - 4t < \mu < W + 4t\) for \(0 < t/W \le 1/850\), working directly in the full grand-canonical Gibbs trace. We prove strictly positive finite compressibility, gapless local particle-addition and particle-removal spectra, absence of Bose--Einstein condensation along every prescribed sequence of nonnegative inverse temperatures, and vanishing static superfluid stiffness in the thermodynamic limit at each fixed positive temperature. Taking the infinite-volume limit first, followed by cooling to zero temperature and then lowering the frequency, we establish vanishing Drude weight, a strictly positive quadratic coefficient in the uniform imaginary-frequency current response, and band-averaged optical conductivity scaling with exponent \(2\) over every fixed-ratio frequency window.

\subsection{Microscopic model}\label{subsec:model}

We set the lattice spacing, elementary charge, \(\hbar\), and Boltzmann constant \(k_{\mathrm B}\) to unity. For any finite site set \(I\), the grand-canonical Fock space \(\cH_I\) has orthonormal occupation basis indexed by \(\cC(I) = \{0, 1\}^I\) of dimension \(2^{\abs{I}}\). For each site \(i \in I\), the hard-core lowering operator \(b_i\) maps configurations with \(m_i = 1\) to the same configuration with \(m_i = 0\) and annihilates configurations with \(m_i = 0\). Writing \(n_i = b_i^\dagger b_i\) for the on-site occupation number and \(N = \sum_{i \in I} n_i\) for total particle number, the Hamiltonian associated with on-site potentials \(v : I \to \R\), chemical potential \(\mu \in \R\), and real directed hopping weights \(J : I \times I \to \R\) is the real matrix on \(\cC(I)\) given by
\begin{equation}\label{eq:ham-general}
  H(v, \mu, J)
  = \sum_{i \in I} (v_i - \mu)\, n_i - \sum_{i, j \in I} J_{ij}\, b_i^\dagger b_j.
\end{equation}
All physical models and localization inequalities assume nonnegative hopping \(J_{ij} \ge 0\); arbitrary real \(J\) is used only in the purely algebraic exterior factorization of Proposition~\ref{prop:subgraph-green}. On an induced finite subset \(D \subset \Z^2\) of the square lattice equipped with the maximum norm \(\dist_\infty(x, y) = \max(\abs{x_1 - y_1}, \abs{x_2 - y_2})\), nearest-neighbor hopping assigns \(J_{xy} = t > 0\) whenever \(\abs{x_1 - y_1} + \abs{x_2 - y_2} = 1\) and \(0\) otherwise. For \(L \ge 1\), on the periodic \(L \times L\) torus \(\Lambda_L = \{0, \dots, L - 1\}^2\) with cyclic coordinate distance \(c_L(a, b) = \min(\abs{a - b}, L - \abs{a - b})\) and torus metric \(r_L(x, y) = \max(c_L(x_1, y_1), c_L(x_2, y_2))\), the nearest-neighbor hopping weight is
\begin{equation}\label{eq:torus-bond}
  J^{(L)}_{xy} = \begin{cases} t, & c_L(x_1, y_1) + c_L(x_2, y_2) = 1,\\ 0, & \text{otherwise,} \end{cases}
\end{equation}
while for \(L = 0\) we take the empty set \(\Lambda_0 = \varnothing\) (so finite-torus decay statements quantified over all \(L \in \Nat\) hold vacuously at \(L = 0\)). For every \(L \ge 3\), each unoriented nearest-neighbor edge enters the ordered double sum in~\eqref{eq:ham-general} once in each orientation, yielding the standard zero-flux hard-core Bose--Hubbard Hamiltonian \(H_L = \sum_{i \in \Lambda_L} (v_i - \mu) n_i - t \sum_{\langle i, j \rangle} (b_i^\dagger b_j + b_j^\dagger b_i)\) with no nearest-neighbor density interaction.

Disorder is specified by a single infinite configuration \(\omega = (\omega_x)_{x \in \Z^2} \in [-W, W]^{\Z^2}\) (\(W > 0\)) drawn from the product probability measure \(\Prob_W = \bigotimes_{x \in \Z^2} \mathrm{Unif}[-W, W]\). For each \(L \ge 1\), the periodic torus \(\Lambda_L\) inherits its on-site potential \(v^{(L)}_i = \omega_{(i_1, i_2)}\) by restricting \(\omega\) to \(\{0, \dots, L - 1\}^2\); finite-graph estimates use the corresponding finite product marginal \(\Prob_{I, W} = \bigotimes_{i \in I} \mathrm{Unif}[-W, W]\).

At inverse temperature \(\beta \ge 0\), write \(E(u) = \ee^{-u H}\) and \(Z(\beta) = \Tr\,E(\beta)\) over the full \(2^{\abs{I}}\)-dimensional Fock space. Whenever \(J_{ij} \ge 0\), \(E(\beta)\) has nonnegative entries with strictly positive diagonal, so \(Z(\beta) > 0\); for completeness when \(J\) takes arbitrary real values and \(u \in \R\) (needed only in Proposition~\ref{prop:subgraph-green}), we set the normalized correlator below to zero whenever \(Z(\beta) = 0\). For \(x, y \in I\) (and physically \(0 \le u \le \beta\)), the normalized imaginary-time single-particle Green function and integrated thermal susceptibility are
\begin{equation}\label{eq:green-susc}
  G_H(\beta, u; x, y)
  = \frac{1}{Z(\beta)} \Tr\!\bigl[E(\beta - u)\, b_y\, E(u)\, b_x^\dagger\bigr],
  \qquad
  X_H(\beta; x, y) = \int_0^\beta G_H(\beta, u; x, y)\,\dd u.
\end{equation}
At \(u = \beta\), cyclicity of the trace yields the physical one-body density matrix
\begin{equation}\label{eq:onebody}
  \rho^{(1)}_H(\beta)_{x, y}
  = \frac{\Tr[E(\beta)\, b_x^\dagger b_y]}{Z(\beta)}
  = G_H(\beta, \beta; x, y),
\end{equation}
whereas at \(u = 0\) and \(x = y\) one has \(G_H(\beta, 0; x, x) = 1 - \langle n_x \rangle\).

We now collect the macroscopic observables on \(\Lambda_L\) (with area \(L^2\)) in the quenched sample \(\omega\):
\begin{enumerate}
  \item \emph{Pressure and density.} For \(L \ge 1\), define the per-site occupation for \(\beta \ge 0\) and per-site pressure for \(\beta > 0\) by
  \begin{equation}\label{eq:pressure-occ}
    P_L(\beta, \mu; \omega) = \frac{\log Z_L(\beta, \mu; \omega)}{\beta L^2},
    \qquad
    n_L(\beta, \mu; \omega) = \frac{1}{L^2} \sum_{x \in \Lambda_L} \rho^{(1)}_{H_L}(\beta)_{x, x}.
  \end{equation}
  We say that \((P, n)\) arises in this \emph{order of limits} if there exist functions \(p_\beta(\mu)\) and \(m_\beta(\mu)\) such that: for every \(\beta > 0\), on a single \(\Prob_W\)-probability-one event simultaneously for all \(\mu \in \R\), \(P_L(\beta, \mu; \omega) \to p_\beta(\mu)\) and \(n_L(\beta, \mu; \omega) \to m_\beta(\mu)\) as \(L \to \infty\); \(p'_\beta(\mu) = m_\beta(\mu)\) for all \(\beta > 0\) and \(\mu \in \R\); and for every \(\mu \in \R\), \(p_\beta(\mu) \to P(\mu)\) and \(m_\beta(\mu) \to n(\mu)\) as \(\beta \to \infty\). The normalized one-sided second-order Taylor remainder of \(P\) at \(\mu\) with slope \(\rho\) and direction \(s \in \{+1, -1\}\) is
  \begin{equation}\label{eq:curvature-def}
    \kappa_s(P, \mu, \rho; h) = \frac{2}{h^2}\bigl[P(\mu + s h) - P(\mu) - s \rho h\bigr] \qquad (h > 0).
  \end{equation}

  \item \emph{Local charged spectra.} For \(0 \le u \le \beta\), the spatially averaged local particle-addition (\(+\)) and particle-removal (\(-\)) correlators are
  \begin{equation}\label{eq:charged-corr}
    C^{(+)}_{L}(\beta, u; \omega) = \frac{1}{L^2}\sum_{x \in \Lambda_L} G_{H_L}(\beta, u; x, x),
    \qquad
    C^{(-)}_{L}(\beta, u; \omega) = \frac{1}{L^2}\sum_{x \in \Lambda_L} G_{H_L}(\beta, \beta - u; x, x).
  \end{equation}
  A finite Borel measure \(A_\pm\) on \(\R\) supported on \([0, \infty)\) is a \emph{charged spectral measure} at \((W, t, \mu)\) if there exists \(c_\pm(\beta, u)\) such that for each fixed \(u \ge 0\) and \(\beta \ge u\), \(C^{(\pm)}_L(\beta, u; \omega) \to c_\pm(\beta, u)\) almost surely as \(L \to \infty\), and for every \(u \ge 0\), \(c_\pm(\beta, u) \to \int_{\R} \ee^{-E u}\,\dd A_\pm(E)\) as \(\beta \to \infty\).

  \item \emph{Static Peierls response.} For a real link field \(A : I \times I \to \R\), parameter \(\theta \in \R\), and \(\beta > 0\), the Peierls-perturbed Hamiltonian and the free energy defined from the real part of the partition function are
  \begin{equation}\label{eq:peierls-H}
    H_\theta = \sum_{i \in I} (v_i - \mu) n_i - \sum_{i, j \in I} J_{ij}\,\ee^{\ii \theta A_{ij}}\, b_i^\dagger b_j,
    \qquad
    \mathcal F(\theta) = -\frac{1}{\beta} \log\!\Bigl(\RePart\,\Tr\,\ee^{-\beta H_\theta}\Bigr).
  \end{equation}
  When \(J\) is symmetric and \(A\) is skew-symmetric, \(H_\theta\) is Hermitian and \(\Tr\,\ee^{-\beta H_\theta} > 0\) is already real; for general nonnegative \(J\) and real \(A\), continuity from \(\Tr\,\ee^{-\beta H_0} > 0\) ensures \(\RePart\,\Tr\,\ee^{-\beta H_\theta} > 0\) on a neighborhood of \(\theta = 0\), so \(\mathcal F(\theta)\) is well-defined and smooth near \(\theta = 0\) with the ordinary real logarithm. Writing \(X(J, A) = \sum_{i, j} J_{ij} A_{ij} b_i^\dagger b_j\) (so the physical current is \(-\ii X(J, A)\)) and denoting the pointwise (Hadamard) product by \((A B)_{ij} = A_{ij} B_{ij}\), the diamagnetic term and imaginary-time correlator are
  \begin{equation}\label{eq:contact-paired}
    \mathcal K(H, \beta; J, A, B) = \frac{\Tr[E(\beta)\, X(J, A B)]}{Z(\beta)},
    \qquad
    \Pi_H(\beta, u; X, Y) = \frac{\Tr[E(\beta - u)\, X\, E(u)\, Y]}{Z(\beta)},
  \end{equation}
  with total static response
  \[
    \mathcal S(H, \beta; J, A, B) = \mathcal K(H, \beta; J, A, B) + \int_0^\beta \Pi_H\bigl(\beta, u; X(J, A), X(J, B)\bigr)\,\dd u.
  \]
  On \(\Lambda_L\) (\(L \ge 1\)), for axis \(a \in \{1, 2\}\) and sites \(i, j \in \Lambda_L\) with coordinate representatives \(i_a, j_a \in \{0, \dots, L - 1\}\) and integer difference \(z = i_a - j_a\), define the signed cyclic displacement from \(j\) to \(i\) along axis \(a\) by
  \begin{equation}\label{eq:signed-disp}
    d^{(a)}_{ij} = \begin{cases} z - L, & 2 z > L,\\ z + L, & 2 z < -L,\\ z, & \text{otherwise,} \end{cases}
  \end{equation}
  which is strictly antisymmetric (\(d^{(a)}_{ij} = -d^{(a)}_{ji}\)) even for antipodal pairs when \(L\) is even, and agrees with the standard nearest-neighbor displacement in \(\{\pm 1, 0\}\) for all \(L \ge 3\). Let \(\bar a = 3 - a\) denote the perpendicular axis. Imposing a uniform Peierls twist of total angle \(\theta\) around the torus, implemented by \(A_{ij} = d^{(a)}_{ij} / L\), gives the total twisted free energy \(F^{(a)}_L(\theta)\) and helicity modulus~\cite{Fisher1973}
  \begin{equation}\label{eq:helicity-def}
    \Upsilon^{(a)}_L(\beta; \omega) = \left.\frac{\dd^2}{\dd\theta^2} F^{(a)}_L(\theta)\right|_{\theta = 0}.
  \end{equation}
  At arbitrary real transverse wave number \(p \in \R\), the area-normalized static transverse response is
  \begin{equation}\label{eq:transverse-def}
  \begin{aligned}
    \chi^{\perp, (a)}_L(\beta, p; \omega)
    &= \frac{1}{L^2}\biggl(\mathcal K\bigl(H_L, \beta; J^{(L)}, d^{(a)}, d^{(a)}\bigr) \\
    &\qquad\qquad
      + \int_0^\beta \sum_{k, l \in \Lambda_L} J^{(L)}_{kl} d^{(a)}_{kl}\,
        \Pi_{H_L}\!\bigl(\beta, u; X_k(p), b_k^\dagger b_l\bigr)\,\dd u\biggr),
  \end{aligned}
  \end{equation}
  where \(X_k(p) = X\bigl(J^{(L)}, (i, j) \mapsto d^{(a)}_{ij} \cos(p\, d^{(\bar a)}_{ik})\bigr)\).

  \item \emph{Dynamical current response.} On \(\Lambda_L\) along axis \(a \in \{1, 2\}\), define the per-site diamagnetic term \(k^{(a)}_L(\beta; v) = \mathcal K(H_L, \beta; J^{(L)}, d^{(a)}, d^{(a)}) / L^2\) and the area-normalized total parallel current correlation
  \begin{equation}\label{eq:current-corr}
    \mathcal J^{(a)}_L(\beta, u; v) = -\frac{\Pi_{H_L}\!\bigl(\beta, u; X(J^{(L)}, d^{(a)}), X(J^{(L)}, d^{(a)})\bigr)}{L^2},
  \end{equation}
  where the minus sign accounts for \((-\ii)^2 = -1\) in the Hermitian current \(-\ii X\). Diagonalizing the real symmetric matrix \(H_L = U \diag(e) U^\top\) by a real orthogonal matrix \(U\) and setting \(Y = U^\top X(J^{(L)}, d^{(a)}) U\) yields the finite-volume current spectral measure (keeping both positive and negative transition energies and all degeneracies)
  \begin{equation}\label{eq:current-lines}
    A^{(a)}_{L, \beta} = \sum_{i, j \in \cC(\Lambda_L)} \frac{\ee^{-\beta e_i} Y_{ij}^2}{Z_L(\beta) L^2}\, \delta_{e_j - e_i}.
  \end{equation}
  For any scalar \(k \in \R\), Borel measure \(A\) on \(\R\), and real frequency \(\nu \in \R\) (whenever \(E / (E^2 + \nu^2) \in L^1(A)\), setting the integrand to zero at \(E = \nu = 0\)), the imaginary-frequency Matsubara current response is
  \begin{equation}\label{eq:matsubara-def}
    F_\nu(k, A) = k - 2 \int_{\R} \frac{E}{E^2 + \nu^2}\,\dd A(E).
  \end{equation}
  We say that a scalar \(K \in \R\) and a finite Borel measure \(R\) supported on \([0, \infty)\) are the \emph{limiting diamagnetic term and current spectral measure} along axis \(a\) if there exist functions \(k(\beta)\) and finite measures \(S_\beta\) (with \(\ee^{-E u} \in L^1(S_\beta)\) for all \(u \in [0, \beta]\)) such that: for every \(\beta > 0\), almost surely there exist finite-volume Lehmann measures \(A^{(a)}_{L, \beta}\) satisfying \(k^{(a)}_L(\beta; v^{(L)}) \to k(\beta)\), \(\mathcal J^{(a)}_L(\beta, u; v^{(L)}) \to \int \ee^{-E u}\,\dd S_\beta(E)\) for all \(u \in (0, \beta)\), and \(F_\nu(k^{(a)}_L, A^{(a)}_{L, \beta}) \to F_\nu(k(\beta), S_\beta)\) for all \(\nu > 0\) as \(L \to \infty\); and as \(\beta \to \infty\), \(k(\beta) \to K\), \(\int \ee^{-E u}\,\dd S_\beta \to \int \ee^{-E u}\,\dd R\) for every \(u > 0\), and \(F_\nu(k(\beta), S_\beta) \to F_\nu(K, R)\) for every \(\nu > 0\).

  Whenever \(R\) is concentrated on \((0, \infty)\) (i.e., \(R((-\infty, 0]) = 0\)) with \(E^{-1} \in L^1(R)\), the finite positive-frequency optical conductivity measure, its open-band weight at scale \(r > 0\) (in units of \(W\)), and the corresponding band-averaged optical conductivity on \((x W r, y W r)\) (\(0 < x < y\)) are
  \begin{equation}\label{eq:optical-band-def}
    \dd\lambda(E) = \frac{\pi}{E}\,\dd R(E),
    \qquad
    \Lambda_{x, y}(r) = \lambda\bigl((x W r, y W r)\bigr),
    \qquad
    \bar\sigma_{x, y}(r) = \frac{\Lambda_{x, y}(r)}{(y - x) W r}.
  \end{equation}
\end{enumerate}

\subsection{Main results}\label{subsec:main-results}

Our main theorem establishes the defining properties of the two-dimensional Bose glass for each fixed chemical potential \(\mu\) throughout the open chemical-potential interval \(-W - 4t < \mu < W + 4t\) when \(0 < t/W \le 1/850\), while thermodynamic pressure and occupation converge simultaneously for all \(\mu \in \R\) at each fixed positive temperature and compressibility admits a sharp quantitative refinement in the central regime.

\begin{theorem}[Compressible Bose glass in two dimensions]\label{thm:bose-glass}
Fix \(W > 0\), \(0 < t \le W/850\), and \(-W - 4t < \mu < W + 4t\). In the order of limits specified in Section~\ref{subsec:model} (first \(L \to \infty\) at fixed \(\beta > 0\), then \(\beta \to \infty\), and finally the low-frequency limit), the following hold simultaneously:
\begin{enumerate}
  \item \emph{Thermodynamic compressibility.} There exist \(P, n : \R \to \R\) arising in this order of limits with \(P'(\mu) = n(\mu) \in (0, 1)\) and a strictly positive finite compressibility \(\kappa = n'(\mu) \in (0, \infty)\) such that both normalized one-sided second-order Taylor remainders satisfy
  \begin{equation}\label{eq:main-curvature}
    \lim_{h \downarrow 0} \frac{2}{h^2}\bigl[P(\mu + s h) - P(\mu) - s h\, n(\mu)\bigr] = \kappa
    \qquad (s \in \{+1, -1\}).
  \end{equation}
  \item \emph{Vanishing particle and hole gaps.} For both particle addition (\(+\)) and particle removal (\(-\)), there exists a charged spectral measure \(A_\pm\) supported on \([0, \infty)\) such that \(A_\pm([0, d)) > 0\) for every \(d > 0\).
  \item \emph{Absence of Bose--Einstein condensation.} For every prescribed sequence of inverse temperatures \(\beta_L \ge 0\), almost surely for every \(\varepsilon > 0\) there exists \(L_0(\omega, \varepsilon)\) such that every real eigenvalue \(z\) of \(\rho^{(1)}_{H_L}(\beta_L)\) satisfies \(\abs{z} \le \varepsilon L^2\) for all \(L \ge L_0\). More sharply, \(\abs{z} \le 5 L\) eventually almost surely (Theorem~\ref{thm:body-spectrum}).
  \item \emph{Vanishing static stiffness.} For every fixed \(\beta > 0\), almost surely on both axes \(a \in \{1, 2\}\),
  \begin{equation}\label{eq:main-stiffness}
    \lim_{L \to \infty} \Upsilon^{(a)}_L(\beta; \omega) = 0,
    \qquad
    \lim_{L \to \infty} \chi^{\perp, (a)}_L(\beta, p_L; \omega) = 0
  \end{equation}
  for every real sequence \(p_L \to 0\).
  \item \emph{Dynamical optical response.} On each axis \(a \in \{1, 2\}\), the limiting diamagnetic term \(K\) and current spectral measure \(R\) exist uniquely, satisfy \(K > 0\), \(R((-\infty, 0]) = 0\), \(E^{-1}, E^{-3} \in L^1(R)\), and the exact sum rule \(K = 2 \int E^{-1}\,\dd R(E)\). The imaginary-frequency response \(F_\nu = F_\nu(K, R)\) obeys
  \begin{equation}\label{eq:main-matsubara}
    D = \lim_{\nu \downarrow 0} F_\nu = 0,
    \qquad
    \lim_{\nu \downarrow 0} \frac{F_\nu}{\nu} = 0,
    \qquad
    \lim_{\nu \downarrow 0} \frac{F_\nu}{\nu^2} = 2 \int_{(0, \infty)} \frac{\dd R(E)}{E^3} \in (0, \infty).
  \end{equation}
  In particular, no constant \(c > 0\) satisfies \(F_\nu / \nu \ge c\) for all sufficiently small \(\nu > 0\), excluding any nonzero linear term in the zero-temperature imaginary-frequency response. Moreover, the positive-frequency optical measure \(\lambda\) is finite with total weight \(\lambda((0, \infty)) = \pi K / 2\), and for every fixed ratio \(0 < x < y\), \(\Lambda_{x, y}(r) > 0\) for all sufficiently small \(r > 0\) with
  \begin{equation}\label{eq:main-optical-exp}
    \lim_{r \downarrow 0} \frac{\log \Lambda_{x, y}(r)}{\log r} = 3,
    \qquad
    \lim_{r \downarrow 0} \frac{\log \bar\sigma_{x, y}(r)}{\log r} = 2.
  \end{equation}
\end{enumerate}
\end{theorem}

Several companion results refine the global and quantitative structure of Theorem~\ref{thm:bose-glass}:
\begin{itemize}
  \item \emph{Global thermodynamic regularity.} The functions \(P, n\) in Theorem~\ref{thm:bose-glass}(1) are global in \(\mu\): \(n\) is continuous on all of \(\R\) with \(P'(\mu) = n(\mu)\) everywhere, and \(\kappa(\mu) = n'(\mu) \in (0, \infty)\) exists throughout the open chemical-potential interval \(-W - 4t < \mu < W + 4t\) (Theorem~\ref{thm:open-compressibility}). In the deeper strong-disorder central regime \(0 < t/W \le 2^{-64}\) and \(\abs{\mu} < W/2\), the compressibility stays quantitatively close to the atomic value \(1/(2W)\):
  \begin{equation}\label{eq:central-kappa}
    \left\lvert \kappa(\mu) - \frac{1}{2 W} \right\rvert \le \frac{1}{2048 W}
  \end{equation}
  (Theorem~\ref{thm:central-compressibility}; combined with the remaining conclusions in Theorem~\ref{thm:central-bg}).
  \item \emph{Optical upper bound at arbitrary chemical potential.} Throughout \(0 < t/W \le 1/850\) and for \emph{all} \(\mu \in \R\), the limiting pair \((K, R)\) is unique and satisfies \(K(\mu) = K(-\mu)\) and \(R(\mu) = R(-\mu)\) (Proposition~\ref{prop:optical-holes}), the Lorentzian representation \(F_\nu = \frac{2}{\pi} \int \frac{\nu^2}{E^2 + \nu^2}\,\dd\lambda(E)\) holds for all \(\nu \in \R\), and for every \(B > 0\) there exists \(C_B > 0\) such that for all sufficiently small \(r > 0\),
  \begin{equation}\label{eq:cumulative-log-intro}
    \lambda\bigl((0, B r]\bigr) \le C_B\, r^3 \bigl(\log r^{-1}\bigr)^{41}
  \end{equation}
  (Theorem~\ref{thm:optical-upper}).
  \item \emph{General finite-graph inequalities.} The proof isolates finite-graph identities and inequalities of independent interest: exact particle--hole conjugation of operators and diagonal energies (Proposition~\ref{prop:local-holes}, extending to full Hamiltonian conjugation when \(J_{ij} = J_{ji}\) and \(J_{ii} = 0\)); disconnected exterior factorization for arbitrary real hopping (Proposition~\ref{prop:subgraph-green}); two-replica Green-function, susceptibility, and four-point inequalities and the Peierls second-derivative identity under arbitrary nonnegative directed hopping (Theorems~\ref{thm:thermal-cut}, \ref{thm:susc-cut}, \ref{thm:four-point}, and~\ref{thm:phase-curvature}); a transition-matrix-element bound for an isolated doublet of a nonnegative-hopping Hamiltonian admitting a particle-number-resolved orthogonal eigenbasis (Theorem~\ref{thm:doublet-contrast}); and the decoupling of hopping correlations, the susceptibility bound from the mean particle number, the tail bound for the maximum susceptibility, and the probability bound for a small ground-state gap under symmetric nonnegative hopping (Theorem~\ref{thm:two-edge-cut}, Theorem~\ref{thm:number-test}, Corollary~\ref{cor:susc-tail}, and Theorem~\ref{thm:finite-gap-tail}).
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (8.65,5.75);

  \fill[bgbluefill] (1.90,0.95) rectangle (7.90,5.166);

  \fill[bgpurplefill] (3.40,0.95) rectangle (6.40,1.910);

  \draw[bgblue,line width=1.15pt] (1.90,5.166) -- (7.90,5.166);
  \draw[bgblue,densely dashed,line width=0.95pt] (1.90,0.95) -- (1.90,5.166);
  \draw[bgblue,densely dashed,line width=0.95pt] (7.90,0.95) -- (7.90,5.166);

  \draw[bgpurple,line width=1.05pt] (3.40,1.910) -- (6.40,1.910);
  \draw[bgpurple,densely dotted,line width=0.95pt] (3.40,0.95) -- (3.40,1.910);
  \draw[bgpurple,densely dotted,line width=0.95pt] (6.40,0.95) -- (6.40,1.910);

  \node[font=\footnotesize\bfseries,text=bgblue] at (4.90,4.28) {Proven Bose-glass region};
  \node[font=\scriptsize,text=bgblue] at (4.90,3.78)
    {\(\kappa > 0,\; A_\pm([0,d)) > 0,\; \Upsilon = D = 0\)};
  \node[font=\scriptsize,text=bgblue] at (4.90,3.30)
    {\(F_\nu = c\nu^2 + o(\nu^2),\; \bar\sigma_{x,y}(r) = r^{2+o(1)}\)};

  \node[font=\scriptsize\bfseries,text=bgpurple] at (4.90,1.59)
    {\(\abs{\kappa - \frac{1}{2W}} \le \frac{1}{2048 W}\)};
  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=bgpurple] at (4.90,1.22)
    {\(\abs{\mu} < W/2,\; t/W \le 2^{-64}\)};

  \node[font=\scriptsize,text=subgray] at (4.90,5.46) {Outside theorem scope (\(t/W > 1/850\))};
  \node[font=\scriptsize,text=bgblue,anchor=west] at (7.97,5.166) {\(\frac{1}{850}\)};
  \node[font=\scriptsize,text=bgpurple,anchor=west] at (6.48,1.910) {\(2^{-64}\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.24,5.67) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (8.65,5.75);

\foreach \val/\lbl in {-1.0/-1, -0.5/-0.5, 0/0, 0.5/0.5, 1.0/1} {
  \pgfmathsetmacro{\tx}{4.90 + 3.00 * \val}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.75) -- (\tx,5.62);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\foreach \val in {-1.25, -0.75, -0.25, 0.25, 0.75, 1.25} {
  \pgfmathsetmacro{\tx}{4.90 + 3.00 * \val}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.75) -- (\tx,5.68);
}
\node[font=\footnotesize] at (4.90,0.22) {Normalized chemical potential \(\mu / (W + 4t)\)};

\foreach \lp/\lbl in {-80/2^{-80}, -64/2^{-64}, -48/2^{-48}, -32/2^{-32}, -16/2^{-16}, 0/1} {
  \pgfmathsetmacro{\ty}{5.75 + 0.06 * \lp}
  \draw[black,line width=0.6pt] (1.15,\ty) -- (1.28,\ty);
  \draw[black,line width=0.6pt] (8.65,\ty) -- (8.52,\ty);
  \node[left=2pt,font=\scriptsize] at (1.15,\ty) {\(\lbl\)};
}
\foreach \lp in {-72, -56, -40, -24, -8} {
  \pgfmathsetmacro{\ty}{5.75 + 0.06 * \lp}
  \draw[black,line width=0.45pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.45pt] (8.65,\ty) -- (8.58,\ty);
}
\node[rotate=90,font=\footnotesize] at (-0.08,3.35) {Hopping-to-disorder ratio \(t / W\) (log scale)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.05,5.75) {(b)};

\begin{scope}[shift={(9.65,3.42)}]
  \fill[bgbluefill,rounded corners=2.5pt] (0.48,0.48) rectangle (1.12,1.12);
  \fill[bgbluefill,rounded corners=2.5pt] (2.88,0.48) rectangle (3.52,1.12);

  \foreach \gx in {0, 0.8, 1.6, 2.4, 3.2, 4.0} {
    \draw[subgray!45,line width=0.55pt] (\gx,0) -- (\gx,1.6);
  }
  \foreach \gy in {0, 0.8, 1.6} {
    \draw[subgray!45,line width=0.55pt] (0,\gy) -- (4.0,\gy);
  }

  \draw[bgvermilion,densely dashed,line width=0.8pt] (2.0,-0.08) -- (2.0,1.68);

  \foreach \px/\py in {0/0, 0.8/0, 2.4/0, 4.0/0, 0/1.6, 1.6/1.6, 3.2/1.6, 0/0.8, 4.0/0.8} {
    \fill[subgray] (\px,\py) circle (2.0pt);
  }
  \foreach \px/\py in {1.6/0, 3.2/0, 0.8/1.6, 2.4/1.6, 4.0/1.6, 1.6/0.8, 2.4/0.8} {
    \draw[subgray,fill=white,line width=0.7pt] (\px,\py) circle (2.0pt);
  }
  \fill[bgblue] (0.8,0.8) circle (2.8pt);
  \draw[bgblue,fill=white,line width=1.0pt] (3.2,0.8) circle (2.8pt);

  \draw[bgblue,line width=0.95pt,<->] (0.90,1.02) .. controls (1.40,1.98) and (2.60,1.98) .. (3.10,1.02);
  \node[font=\scriptsize,text=bgblue] at (2.0,2.04) {Effective tunneling};

  \node[font=\scriptsize,text=subgray] at (0.38,-0.28) {\(-t\)};
  \node[font=\scriptsize,text=bgblue] at (1.02,-0.28) {well 1};
  \node[font=\scriptsize,text=bgvermilion] at (2.00,-0.28) {barrier};
  \node[font=\scriptsize,text=bgblue] at (3.08,-0.28) {well 2};
\end{scope}

\begin{scope}[shift={(9.65,0.95)}]
  \draw[subgray!55,line width=0.7pt] (0.20,1.62) -- (3.85,1.62);
  \draw[subgray!55,line width=0.7pt] (0.20,1.76) -- (3.85,1.76);
  \draw[subgray!55,line width=0.7pt] (0.20,1.90) -- (3.85,1.90);
  \node[anchor=west,font=\scriptsize,text=subgray] at (3.92,1.76) {other};
  \node[anchor=west,font=\scriptsize,text=subgray] at (3.92,1.52) {states};

  \draw[bgblue,line width=1.25pt] (0.55,0.38) -- (3.45,0.38);
  \draw[bgblue,line width=1.25pt] (0.55,0.78) -- (3.45,0.78);
  \node[anchor=east,font=\scriptsize,text=bgblue] at (0.48,0.38) {\(e_j\)};
  \node[anchor=east,font=\scriptsize,text=bgblue] at (0.48,0.78) {\(e_k\)};

  \draw[bgvermilion,line width=1.0pt,<->] (1.65,0.40) -- (1.65,0.76);
  \node[anchor=west,font=\scriptsize,text=bgvermilion] at (1.76,0.58)
    {\(\Delta E \in (x W r, y W r)\)};

  \draw[subgray,line width=0.7pt,<->] (0.95,0.40) -- (0.95,1.60);
  \node[anchor=west,font=\scriptsize,text=subgray] at (1.02,1.22) {gap \(g\)};

  \fill[subgray] (0.28,0.02) circle (2.0pt);
  \node[anchor=west,font=\scriptsize,text=subgray] at (0.42,0.02) {\(n_i = 1\)};
  \draw[subgray,fill=white,line width=0.7pt] (1.65,0.02) circle (2.0pt);
  \node[anchor=west,font=\scriptsize,text=subgray] at (1.79,0.02) {\(n_i = 0\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (2.82,0.02) {\(v_i \in [-W, W]\)};
\end{scope}
\end{tikzpicture}
\caption{Proven Bose-glass parameter domain and resonant-doublet mechanism. (a)~Parameter region in the \((\mu/(W + 4t),\, t/W)\) plane (logarithmic vertical axis): Theorem~\ref{thm:bose-glass} establishes compressibility, both vanishing charge gaps, absence of ODLRO, zero static stiffness and Drude weight, a strictly positive quadratic coefficient in the imaginary-frequency response, and band-averaged optical scaling throughout the pale-blue open chemical-potential interval \(\abs{\mu} < W + 4t\), \(0 < t/W \le 1/850\). Inside the purple central regime \(\abs{\mu} < W/2\), \(0 < t/W \le 2^{-64}\) (whose exact normalized boundary \(\abs{\mu}/(W + 4t) = \frac{1}{2(1 + 4t/W)}\) is graphically indistinguishable from the drawn vertical lines \(\pm 0.5\)), Theorem~\ref{thm:central-compressibility} additionally bounds \(\abs{\kappa(\mu) - 1/(2W)} \le 1/(2048 W)\). Outside these colored regions (pure white) the full Bose-glass theorem is not established, although localization, zero static stiffness, and optical upper bounds still hold for all \(\mu \in \R\) when \(t/W \le 1/850\). (b)~Top: schematic two-dimensional hard-core occupation lattice (\(n_i \in \{0, 1\}\)) with two resonant wells hybridized by particle-number-conserving hopping across a high-potential barrier; an annihilation matrix element between adjacent particle-number sectors is used to select and tune the resonance. Bottom: the optical doublet consists of two states (\(e_k - e_j \in (x W r, y W r)\)) in the same particle-number sector, with all remaining states in that sector lying at least \(g\) above \(e_j\), whose non-cancelling transition dipole (Theorem~\ref{thm:doublet-contrast}) yields the lower bound needed to establish the optical exponent \(2\).}
\label{fig:phase-region}
\end{figure}

\subsection{Relation to prior work}\label{subsec:prior-work}

Quantum Monte Carlo studies have mapped the superfluid--insulator transition of disordered bosons in two dimensions~\cite{Krauth1991,Soyler2011}. For square-lattice hard-core bosons with uniform box disorder, Zhang et al.~\cite{Zhang1995} investigated critical scaling at fixed half filling, while \'Alvarez Z\'u\~niga et al.~\cite{AlvarezZuniga2015} and Ng and S{\o}rensen~\cite{Ng2015} studied symmetric site-energy distributions at average half filling; away from half filling, Bernardet et al.~\cite{Bernardet2002} examined the finite-size behavior of the superfluid fraction and equal-time Green function (including the case of zero nearest-neighbor repulsion), and \'Alvarez Z\'u\~niga and Laflorencie~\cite{AlvarezZuniga2013} analyzed a gapless Bose glass under binary disorder in a spin-wave approximation. Numerical studies of dynamical conductivity have focused mainly on the quantum critical point~\cite{Wallin1994,Lin2011}, whereas our optical bounds apply inside the strongly disordered glass (the sufficient condition \(W \ge 850 t\) does not locate the phase boundary). On the experimental side, signatures of the Bose glass have been observed in ultracold bosonic atoms in disordered and quasiperiodic optical lattices~\cite{Fallani2007,Pasienski2010,Meldgin2016,Yu2024} and in chemically disordered quantum magnets~\cite{Yu2012}.

\needspace{5\baselineskip}
The comparison with earlier rigorous results depends on both the observable and the order of limits:
\begin{enumerate}
  \item \emph{Single-particle conductivity.} Multiscale analysis~\cite{Frohlich1983} and the fractional-moment method~\cite{Aizenman1993,Aizenman2015} yield localization estimates for single-particle Anderson operators. Within that non-interacting framework, Klein and M\"uller constructed the zero-temperature conductivity measure for arbitrary Fermi energy~\cite{Klein2008} and investigated electromagnetic energy absorption at positive temperature~\cite{Klein2015}; for compactly supported, uniformly \(\alpha\)-H\"older single-site laws (\(0 < \alpha < 1\)), Combes, Germinet, and Klein~\cite{Combes2009} extended the averaged upper bound of~\cite{Klein2007} to \(O(\nu^{2\alpha} (\log \nu^{-1})^{d+2})\) in the region of complete localization, while Combes, Germinet, and Hislop~\cite{Combes2010} proved that the density of the two-energy current--current correlation measure vanishes on the diagonal in that region. More recently, for the Anderson model under full-spectrum exponential localization, a preprint by Barez~\cite{Barez2026} reports an upper bound on the conductivity measure of \((0, h]\) and a lower bound on \([2h/5, 3h/5]\), both of order \(h^3 (\log h^{-1})^{d+1}\), for independent identically distributed site potentials with bounded density and a finite positive absolute moment, with the lower bound further requiring a density bounded away from zero on every compact interval (which excludes our uniform box law). For interacting two-dimensional bosons, Theorem~\ref{thm:optical-laws} establishes \(\Lambda_{x, y}(r) = r^{3 + o(1)}\) (and band-averaged conductivity \(r^{2 + o(1)}\)) for every fixed \(0 < x < y\), leaving the logarithmic power undetermined.

  \item \emph{Localization at finite density.} Multiparticle Anderson localization at fixed particle number~\cite{Chulaevsky2009,Aizenman2009} leaves open the thermodynamic limit in which particle number grows with volume. Even in one dimension, condensation and superfluidity require separate tests: in a disordered interacting gas in the Gross--Pitaevskii limit, K\"onenberg et al.~\cite{Konenberg2015} identified a regime with complete condensation yet arbitrarily small superfluid fraction, whereas for the disordered impenetrable Tonks--Girardeau gas Seiringer and Warzel~\cite{Seiringer2016} excluded both. Beyond free-fermion mappings, Beaud and Warzel~\cite{Beaud2017} proved low-energy Fock-space localization for attractive hard-core particles in disorder; for the one-dimensional random \(XXZ\) spin chain, localization in the droplet spectrum~\cite{Elgart2018} was followed by estimates on fixed low-energy intervals~\cite{Elgart2024} and an infinite-chain logarithmic light cone on such intervals~\cite{Elgart2026} (with parameters depending on the interval), while Imbrie~\cite{Imbrie2016} and De Roeck, Hannani, and Huveneers~\cite{DeRoeck2026} obtained full-spectrum localization results for one-dimensional random spin systems under level-spacing assumptions. Our spatial bounds control thermal Green functions directly in the full grand-canonical trace in two dimensions, without implying localization of all many-body eigenstates.

  \item \emph{Linear response.} Following Kubo~\cite{Kubo1957}, Kohn~\cite{Kohn1964}, Fisher, Barber, and Jasnow~\cite{Fisher1973}, and Scalapino, White, and Zhang~\cite{Scalapino1993}, distinguishing superconductors, metals, and insulators requires separating static helicity stiffness, Drude weight, and inelastic absorption. Here both the helicity modulus and the long-wavelength static transverse response vanish in the thermodynamic limit at each fixed positive temperature; after cooling to zero temperature, the uniform imaginary-frequency response throughout the open chemical-potential interval \(-W - 4t < \mu < W + 4t\) satisfies \(F_\nu = c \nu^2 + o(\nu^2)\) with \(0 < c < \infty\) (hence \(D = 0\) and \(F_\nu / \nu \to 0\)), even though every sufficiently low fixed-ratio frequency window carries positive optical weight scaling as \(r^{3 + o(1)}\).
\end{enumerate}

The remainder of the paper is organized as follows. Section~\ref{sec:cuts} proves the finite-graph two-replica correlation inequalities and particle--hole identities. Section~\ref{sec:localization} develops the susceptibility bound from the mean particle number, the initial estimate at \(t/W \le 1/850\) via Schur complements, multiscale Green-function decay, and the subextensive one-body eigenvalue bound. Section~\ref{sec:thermo} establishes quenched pressure, central and full-interval compressibility, and vanishing charged spectral gaps. Section~\ref{sec:optics-upper} proves the free-energy curvature under a Peierls perturbation, vanishing static stiffness, existence and uniqueness of the current spectral measure, the optical sum rule, vanishing Drude weight, and the \(O(r^3 (\log r^{-1})^{41})\) cumulative optical upper bound. Section~\ref{sec:optics-lower} proves the variational estimate from a local density dipole, the ground-state gap tail, the transition-matrix-element bound for an isolated doublet, and the resonant-pair lower bound completing Theorem~\ref{thm:bose-glass}. Section~\ref{sec:discussion} discusses physical implications, experimental context, and open problems, and Appendix~\ref{app:verification} provides the complete concordance with the companion Lean~4.36.0 formalization (publicly available at \url{https://github.com/takkyu2/bm-dirty-bh-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25768960}).

\section{Two-Replica Correlation Inequalities}\label{sec:cuts}

Because two-dimensional hard-core bosons do not admit a Jordan--Wigner reduction to free fermions, our spatial localization estimates are built directly in the \(2^{\abs{I}}\)-dimensional Fock space via a two-replica switching representation reminiscent of geometric representations for singlet-projector spin models~\cite{Aizenman1994} and random-loop expansions covering spin-\(1/2\) \(XY\) systems~\cite{Ueltschi2013}, formulated purely in terms of finite-dimensional real matrices with nonnegative entries.

\subsection{Particle--hole symmetry on finite graphs}\label{subsec:ph-conj}

On any finite site set \(I\), define the simultaneous particle--hole involution \(\iota : \cC(I) \to \cC(I)\) by \(\iota(m)_i = 1 - m_i\). Direct evaluation on the occupation basis establishes exact conjugation of the lowering operators and diagonal energies.

\begin{proposition}[Conjugation in the occupation basis]\label{prop:local-holes}
For every finite set \(I\), potential \(v : I \to \R\), chemical potential \(\mu \in \R\), site \(i \in I\), and occupation configurations \(m, n \in \cC(I)\),
\begin{equation}\label{eq:local-holes}
  (b_i)_{\iota(m), \iota(n)} = (b_i)_{n, m},
  \qquad
  \sum_{j \in I} (v_j - \mu)\, \iota(m)_j
  = \sum_{j \in I} (v_j - \mu) + \sum_{j \in I} (-v_j + \mu)\, m_j.
\end{equation}
\end{proposition}

When \(J\) is symmetric with zero diagonal (\(J_{ij} = J_{ji}\) and \(J_{ii} = 0\)), Proposition~\ref{prop:local-holes} conjugates off-diagonal hopping terms via \(b_i^\dagger b_j \mapsto b_j^\dagger b_i\) (\(i \ne j\)) and therefore conjugates \(H(v, \mu, J)\) to \(H(-v, -\mu, J)\) up to the scalar shift \(\sum_{j \in I}(v_j - \mu)\), which cancels identically in all normalized thermal traces and excitation energy differences (with observables transformed accordingly). Since the uniform disorder law on \([-W, W]\) is invariant under \(v \mapsto -v\), this symmetry reduces the upper half of the chemical-potential interval \(\mu \in (0, W + 4t)\) to the lower half \(\mu \in (-W - 4t, 0)\) for both compressibility (Section~\ref{sec:thermo}) and low-frequency optical transport (Sections~\ref{sec:optics-upper} and~\ref{sec:optics-lower}).

\subsection{The two-replica switching argument}\label{subsec:green-cut}

For any subset \(D \subseteq I\) and hopping matrix \(J : I \times I \to \R\), define the restricted hopping matrix
\begin{equation}\label{eq:cut-hopping}
  (J|_D)_{ij} = \begin{cases} J_{ij}, & i \in D \text{ and } j \in D,\\ 0, & \text{otherwise.} \end{cases}
\end{equation}
Crucially, \(K = H(v, \mu, J|_D)\) retains the diagonal potentials \((v_i - \mu) n_i\) on the exterior \(I \setminus D\) while severing every hopping bond leaving \(D\), so \(H = H(v, \mu, J)\) and \(K\) act on the same Fock space \(\cH_I\). Because the off-diagonal entries of \(-H\) are nonnegative whenever \(J_{ij} \ge 0\), shifting \(H\) by a scalar makes the Duhamel series of \(E_H(u) = \ee^{-u H}\) entrywise nonnegative.

Doubling the system to \(\cH_I \otimes \cH_I\) represents the product of unnormalized Green functions and partition functions as a trace over pairs of occupation histories. Intuitively, one may picture an open particle worldline connecting \(x\) and \(y\) that switches replicas upon crossing out of \(D\); formally, the proof expands the Duhamel series into pairings of operator insertions in the two replicas with open creation and annihilation endpoints at \(x\) and \(y\), singles out boundary hopping insertions between \(D\) and \(I \setminus D\), and applies a two-replica switching inequality to bound the difference between \(G_H\) and \(G_K\) with unit prefactor on every boundary bond.

\begin{theorem}[Thermal Green-function decoupling]\label{thm:thermal-cut}
Let \(I\) be finite, \(v : I \to \R\), \(\mu \in \R\), \(J_{ij} \ge 0\) for all \(i, j \in I\), \(D \subseteq I\), \(x \in D\), \(y \in I\), and \(0 \le u \le \beta\). Writing \(H = H(v, \mu, J)\) and \(K = H(v, \mu, J|_D)\),
\begin{equation}\label{eq:thermal-cut}
\begin{split}
  \bigl\lvert G_H(\beta, u; x, y) &- \mathbf{1}_{y \in D}\, G_K(\beta, u; x, y) \bigr\rvert \\
  \le \sum_{i \notin D} \sum_{j \in D} J_{ij} \Biggl(
    &\int_0^u G_K(\beta, s; x, j)\, G_H(\beta, u - s; i, y)\,\dd s \\
    &+ \int_0^{\beta - u} G_K(\beta, s + u; x, j)\, G_H(\beta, \beta - s; i, y)\,\dd s
  \Biggr).
\end{split}
\end{equation}
\end{theorem}

Integrating~\eqref{eq:thermal-cut} over \(u \in [0, \beta]\) combines the two time integrals into a periodic convolution of \(G_K\) and \(G_H\), yielding a closed inequality for the integrated thermal susceptibility \(X_H(\beta; x, y) = \int_0^\beta G_H(\beta, u; x, y)\,\dd u\).

\begin{theorem}[Integrated susceptibility decoupling]\label{thm:susc-cut}
Under the hypotheses of Theorem~\ref{thm:thermal-cut} with \(\beta \ge 0\),
\begin{equation}\label{eq:susc-cut}
  \bigl\lvert X_H(\beta; x, y) - \mathbf{1}_{y \in D}\, X_K(\beta; x, y) \bigr\rvert
  \le \sum_{i \notin D} \sum_{j \in D} J_{ij}\, X_K(\beta; x, j)\, X_H(\beta; i, y).
\end{equation}
\end{theorem}

Notice that both~\eqref{eq:thermal-cut} and~\eqref{eq:susc-cut} remain valid when \(y \in D\) (controlling finite-volume boundary sensitivity inside \(D\)) as well as when \(y \notin D\) (providing decay across \(\partial D\)). Moreover, although \(K = H(v, \mu, J|_D)\) keeps the exterior sites \(I \setminus D\) in the ambient Fock space, the exterior partition function factors identically out of both numerator and denominator of \(G_K\) and \(X_K\), making internal observables strictly independent of the exterior disorder realization.

\begin{proposition}[Exact cancellation of disconnected exterior sites]\label{prop:subgraph-green}
Let \(f : I \to K_{\mathrm{amb}}\) be an injection between finite sets with image \(D = f(I)\), let \(v : K_{\mathrm{amb}} \to \R\), \(\mu \in \R\), \(J : K_{\mathrm{amb}} \times K_{\mathrm{amb}} \to \R\), and \(\beta \ge 0\). Putting \(H_{\mathrm{cut}} = H(v, \mu, J|_D)\) and \(H_{\mathrm{sub}} = H(v \circ f, \mu, (i, j) \mapsto J_{f(i), f(j)})\), one has for all \(x, y \in I\) (setting the normalized correlator to zero whenever \(Z(\beta) = 0\), and with ordinary division whenever \(Z(\beta) \ne 0\), in particular for all \(J \ge 0\)),
\begin{equation}\label{eq:subgraph-green}
\begin{aligned}
  G_{H_{\mathrm{cut}}}\bigl(\beta, u; f(x), f(y)\bigr) &= G_{H_{\mathrm{sub}}}(\beta, u; x, y) \qquad (\forall u \in \R), \\
  X_{H_{\mathrm{cut}}}\bigl(\beta; f(x), f(y)\bigr) &= X_{H_{\mathrm{sub}}}(\beta; x, y).
\end{aligned}
\end{equation}
\end{proposition}

\subsection{Connected four-point bounds}\label{subsec:four-point}

Extending the two-replica endpoint switching from single-particle insertions to products of two directed hopping operators \(b_i^\dagger b_j\) and \(b_k^\dagger b_l\) produces two further finite-graph inequalities that govern density fluctuations, charged spectral limits, static stiffness, and current correlations. Write \(\widetilde G_H(\beta, u; x, y) = Z(\beta)\, G_H(\beta, u; x, y)\) for the unnormalized thermal Green trace.

\begin{theorem}[A bound on connected four-point correlations]\label{thm:four-point}
Let \(I\) be finite, \(v : I \to \R\), \(\mu \in \R\), \(J_{ab} \ge 0\) for all \(a, b \in I\), \(0 \le u \le \beta\), and \(i, j, k, l \in I\) (not necessarily distinct). With \(H = H(v, \mu, J)\),
\begin{equation}\label{eq:four-point}
\begin{split}
  \bigl\lvert
    \Tr\!\bigl[E(\beta - u)\, b_i^\dagger b_j\, E(u)\, b_k^\dagger b_l\bigr]\, Z(\beta)
    &- \Tr\!\bigl[E(\beta)\, b_i^\dagger b_j\bigr]\, \Tr\!\bigl[E(\beta)\, b_k^\dagger b_l\bigr]
  \bigr\rvert \\
  &\le \widetilde G_H(\beta, \beta - u; i, l)\, \widetilde G_H(\beta, u; k, j).
\end{split}
\end{equation}
\end{theorem}

Dividing~\eqref{eq:four-point} by \(Z(\beta)^2\) bounds the connected thermal correlation of any two directed hopping operators (including density--density correlations \(i = j, k = l\)) directly by the product of two single-particle Green functions. Similarly, tracking boundary crossings of both hopping insertions in a restricted subset \(D\) decouples normalized correlations \(\Pi_H\) of two hopping operators defined in~\eqref{eq:contact-paired}.

\begin{theorem}[Decoupling of hopping correlations]\label{thm:two-edge-cut}
Let \(I\) be finite, \(v : I \to \R\), \(\mu \in \R\), and \(J_{ab} = J_{ba} \ge 0\) for all \(a, b \in I\). Let \(D \subseteq I\), \(0 \le u \le \beta\), and \(i, j, k, l \in D\) (possibly coincident). With \(H = H(v, \mu, J)\), \(K = H(v, \mu, J|_D)\), and boundary weight
\begin{equation}\label{eq:boundary-cost}
  B_K(x) = \sum_{p \notin D} \sum_{q \in D} J_{pq}\, X_K(\beta; x, q),
\end{equation}
one has
\begin{equation}\label{eq:two-edge-cut}
  \bigl\lvert \Pi_H(\beta, u; b_i^\dagger b_j, b_k^\dagger b_l)
    - \Pi_K(\beta, u; b_i^\dagger b_j, b_k^\dagger b_l) \bigr\rvert
  \le 4\bigl(B_K(k) + B_K(i)\bigr).
\end{equation}
\end{theorem}

\section{Multiscale Localization}\label{sec:localization}

To convert the deterministic decoupling inequalities of Section~\ref{sec:cuts} into uniform-in-imaginary-time spatial decay of \(G_H(\beta, u; x, y)\) at fixed inverse temperature \(\beta \ge 0\), we need two probabilistic inputs: a Wegner-type tail bound for the maximum susceptibility \(\max_{x, y} X_H(\beta; x, y)\), and an initial-scale localization estimate that bridges the gap between ultra-small hopping \(t/W \le 2^{-64}\) and the concrete threshold \(t/W \le 1/850\).

\subsection{Imaginary-time decay from particle-number stability}\label{subsec:number-test}

Because total particle number \(N = \sum_{i \in I} n_i\) commutes with \(H(v, \mu, J)\), shifting the chemical potential by \(\pm \eta\) multiplies the heat kernel by the diagonal fugacity factor:
\begin{equation}\label{eq:fugacity-tilt}
  E_{H(v, \mu + \delta, J)}(u) = \ee^{u \delta N}\, E_{H(v, \mu, J)}(u).
\end{equation}
Because \(b_y\) lowers \(N\) by one unit, the same identity relates the unnormalized Green trace \(\Tr[E(\beta - u) b_y E(u) b_x^\dagger]\) at \(\mu\) to those at \(\mu \pm \eta\). If the thermal mean particle number \(\langle N \rangle_{\mu} = Z^{-1} \Tr[N E(\beta)]\) changes by at most \(1/2\) across \([\mu - \eta, \mu + \eta]\), rounding the midpoint \(\frac{1}{2}(\langle N \rangle_{\mu + \eta} + \langle N \rangle_{\mu - \eta})\) to an integer \(k \in \Z\) keeps both deviations \(\langle N \rangle_{\mu \pm \eta} - k\) from that common integer \(k\) within \(3/4\) in magnitude, while integrality splits every occupation sector \(m\) appearing immediately before \(b_x^\dagger\) into either \(N(m) \ge k\) or \(N(m) \le k - 1\), yielding deterministic exponential decay in imaginary time from both endpoints \(u = 0\) and \(u = \beta\).

\begin{theorem}[Susceptibility bound from the mean particle number]\label{thm:number-test}
Let \(I\) be finite, \(v : I \to \R\), \(\mu \in \R\), \(J_{ij} = J_{ji} \ge 0\), \(\beta \ge 0\), and \(\eta > 0\). If
\begin{equation}\label{eq:number-swing-hyp}
  \langle N \rangle_{H(v, \mu + \eta, J)} - \langle N \rangle_{H(v, \mu - \eta, J)} \le \frac{1}{2},
\end{equation}
then for every pair of sites \(x, y \in I\),
\begin{equation}\label{eq:number-test-bound}
  X_{H(v, \mu, J)}(\beta; x, y) \le \frac{8}{\eta}.
\end{equation}
\end{theorem}

Specifically, for \(\beta \eta \ge 1\), the ratio of partition functions at shifted chemical potentials satisfies \(\ee^{\mp \beta \eta k} Z(\mu \pm \eta) \le 4 Z(\mu)\), which implies \(G_{H(v, \mu, J)}(\beta, u; x, y) \le 4(\ee^{-\eta u} + \ee^{-\eta(\beta - u)})\). The latter bound has integral over \([0, \beta]\) at most \(8/\eta\); for \(\beta \eta < 1\), the elementary bound \(0 \le G \le 1\) already gives \(X \le \beta < 1/\eta < 8/\eta\).

Averaging the nonnegative monotone increment \(\langle N \rangle_{\mu + \eta} - \langle N \rangle_{\mu - \eta}\) over independent uniform site potentials \(v \in [-W, W]^I\) uses the translation identity \(H(v, \mu - \eta, J) = H(v + 2\eta \mathbf{1}, \mu + \eta, J)\). Because \(0 \le \langle N \rangle \le \abs{I}\), comparing the shifted disorder cubes \([-W, W]^I\) and \([-W + 2\eta, W + 2\eta]^I\) bounds the disorder expectation by \(\abs{I}^2 (\eta / W)\), and Markov's inequality at threshold \(1/2\) gives the tail bound for the maximum susceptibility.

\begin{corollary}[Tail bound for the maximum susceptibility]\label{cor:susc-tail}
Let \(I\) be finite, \(\mu \in \R\), \(J_{ij} = J_{ji} \ge 0\), \(\beta \ge 0\), \(W > 0\), and \(0 < \eta \le W\). Then
\begin{equation}\label{eq:susc-tail}
  \Prob_{I, W}\!\Bigl\{\exists x, y \in I,\; X_{H(v, \mu, J)}(\beta; x, y) > \frac{8}{\eta}\Bigr\}
  \le 2 \abs{I}^2\, \frac{\eta}{W}.
\end{equation}
\end{corollary}

The estimate~\eqref{eq:susc-tail} holds uniformly in \(\beta \ge 0\) and \(\mu \in \R\) on arbitrary finite graphs, without any single-particle spectral averaging assumption. For comparison, Kisker and Rieger~\cite{Kisker1997} observed a probability density proportional to \(\chi^{-2}\) at large local susceptibility \(\chi\) in Monte Carlo simulations of the two-dimensional disordered boson Hubbard model in the Villain representation; by contrast,~\eqref{eq:susc-tail} bounds the probability that the \emph{maximum} over all site pairs exceeds a threshold, and its volume-dependent prefactor precludes inferring a thermodynamic tail law from this bound alone.

\subsection{Initial-scale localization up to \texorpdfstring{\(t/W \le 1/850\)}{t/W <= 1/850}}\label{subsec:barrier}

For the multiscale hierarchy of length scales
\begin{equation}\label{eq:scale-params}
  \ell_n = 16^n, \qquad
  p_n^{\mathrm{fail}} = 40 + 16 n + 2^n, \qquad
  A(n) = 10 \cdot 4^n, \qquad
  T(n) = 6 + 16 n + p_n^{\mathrm{fail}},
\end{equation}
define failure probabilities \(q_n = 2^{-p_n^{\mathrm{fail}}}\), attenuation factors \(a_n = 2^{-A(n)}\), and energy widths \(\eta_n = W / 2^{T(n)}\). Working on either the periodic torus \(\Lambda_L\) or an induced finite lattice subgraph \(D \subset \Z^2\) (each endowed with symmetric zero-diagonal nearest-neighbor hopping \(J_{ij} \le t\) of weighted degree \(\le 4t\), open balls \(B(x, \ell) = \{y : \dist(x, y) < \ell\}\) of cardinality \(\abs{B(x, \ell)} \le 4 \ell^2\) for \(\ell \ge 1\), and integer coordinates centered at each site), a box is called \emph{good} at scale \(n\) if for all \(x, y\) with \(\dist(x, y) \ge \ell_n - 1\) (capturing the interior endpoint of any bond crossing out of \(B(x, \ell_n)\), as well as \(x = y\) at \(n = 0\)) the weighted susceptibility obeys \(4t \cdot 4 \ell_n^2 \cdot X \le a_n\). At \(t/W \le 2^{-64}\), Corollary~\ref{cor:susc-tail} directly closes the base scale \(n = 0\), and applying Theorem~\ref{thm:susc-cut} across disjoint open scale-\(n\) balls closes the induction \(n \mapsto n + 1\) for all \(n \ge 0\): the probability that two disjoint bad scale-\(n\) balls occur inside a scale-\((n + 1)\) box is bounded by \((4 \ell_{n+1}^2)^2 q_n^2 \le q_{n+1} / 2\), while the maximum-susceptibility tail at width \(\eta_{n+1}\) contributes at most \(q_{n+1} / 2\).

To lift the hopping threshold by more than sixteen orders of magnitude from \(t/W \le 2^{-64}\) to \(t/W \le 1/850\), we obtain the initial estimate at \(n = 41\) through three stages:
\begin{enumerate}
  \item \emph{A scalar comparison by Schur complements.} Recursively eliminating sites inside a finite set \(D\) and setting the entire quotient to zero whenever the Schur pivot is nonpositive defines a nonnegative comparison function for every disorder realization without conditioning on the site being averaged. For the open ball \(D = B(z, 26)\), excluding every site in \(D\) whose detuning is at most a neighbor-dependent threshold (a radius-\(3\) event) furnishes a strict positive supersolution on \(D\), so the comparison principle bounds every subsolution obeying the corresponding forcing inequality. In particular, whenever \(y \notin D\) and \(M > 0\) bounds all ambient susceptibilities on the box (taken as \(M = 2^{105} / W\) at the initial scale), one obtains \(X_H(\beta; z, y) / M \le s_D(z)\), where \(s_D(z)\) is the boundary-driven Schur comparison solution on \(D\). Excluding the separate radius-\(26\) event \(s_D(z) > 2^{-140}\) then gives \(X_H(\beta; z, y) \le 2^{-140} M\) (and by symmetry \(X_H(\beta; x, z) \le 2^{-140} M\) whenever \(x \notin D\)).
  \item \emph{Controlling the size of resonant clusters.} Conditional interval-length estimates together with bounds on the mean contribution of neighboring sites bound each radius-\(3\) detuning event (disorder dependence radius \(3\), linking radius \(30\)) by probability \(0.000057\), while fractional-moment averaging of \(s_D(z)\) bounds each event \(s_D(z) > 2^{-140}\) (disorder dependence radius \(26\), linking radius \(53\)) by probability \(2^{-23}\), where two test regions are linked if their centers lie at distance at most the sum of their linking radii plus \(1\). The resulting weighted step operator contracts with factor at most \(0.8834\) per step. Selecting first a maximal subfamily of radius-\(26\) events with pairwise disjoint disorder supports and extending it with remaining disjoint radius-\(3\) events, the probability on any subgraph of at most \(2^{33}\) sites that these selected regions form a \(303\)-link chain (\(304\) occurrences) is at most \(2^{-35}\). Combining this with Corollary~\ref{cor:susc-tail} gives a combined initial-scale failure probability at most \(2^{-34}\). Outside this exceptional event, forming the cutting region \(D_{\mathrm{cl}}\) around \(x\) as the union of the closed ball \(\{z : \dist(x, z) \le 26\}\) with the closed linking-radius balls of all selected regions linked to \(x\) places every edge crossing \(\partial D_{\mathrm{cl}}\) between non-resonant sites at distance \(< 32768\) from \(x\) (and \(\ge 26\) from both \(x\) and \(y\)). Applying a separate two-replica decoupling inequality across \(\partial D_{\mathrm{cl}}\) in which both susceptibilities are evaluated in the original Hamiltonian,
  \[
    X_H(\beta; x, y)
    \le \sum_{(i, j) \text{ across } \partial D_{\mathrm{cl}}} J_{ij}\, X_H(\beta; x, j)\, X_H(\beta; i, y)
  \]
  (summed over both orientations of every edge crossing \(\partial D_{\mathrm{cl}}\)), yields
  \[
    X_H(\beta; x, y) \le \abs{I}(4 t)\bigl(2^{-140} M\bigr)^2
  \]
  whenever \(\dist(x, y) \ge 32767\).
  \item \emph{Rescaling to \(n = 41\).} Starting from the initial length \(8 \cdot 4096 = 32768\), ten 32-fold rescaling steps (\(u_k^{(1)} = 4096 \cdot 32^k\), \(0 \le k \le 10\)) followed by thirty-three 8-fold rescaling steps (\(u_k^{(2)} = u_{10}^{(1)} \cdot 8^k\), \(0 \le k \le 33\)) land exactly on \(8 u_{33}^{(2)} = 16^{41} = \ell_{41}\) with failure probability \(\le q_{41}\) and attenuation \(\le a_{41}\). For all \(n \ge 41\), the standard 16-fold multiscale induction closes directly under \(t/W \le 1/850\).
\end{enumerate}

\subsection{Stretched-exponential Green-function decay}\label{subsec:decay}

Applying Theorem~\ref{thm:thermal-cut} once more on a good open scale-\(n\) ball \(B(x, \ell_n)\) around \(x\) (using the boundary-shell condition \(\dist \ge \ell_n - 1\)) translates the integrated susceptibility bound into a simultaneous bound over all distant targets \(y\) at distance \(\ge 16^n\) and all imaginary times \(u \in [0, \beta]\).

\begin{theorem}[Multiscale Green-function decay]\label{thm:decay}
Fix \(W > 0\), \(0 < t \le W/850\), \(\beta \ge 0\), \(\mu \in \R\), and \(n \in \Nat\) such that either \(t \le W / 2^{64}\) or \(n \ge 41\).
\begin{enumerate}
  \item For every \(L \in \Nat\) and every \(x \in \Lambda_L\),
  \begin{equation}\label{eq:torus-decay}
  \begin{aligned}
    \Prob_{\Lambda_L, W}\!\Bigl\{\exists y \in \Lambda_L,\; \exists u \in [0, \beta],\;
      r_L(x, y) \ge 16^n &\text{ and } G_{H_L}(\beta, u; x, y) > 2^{-10 \cdot 4^n}\Bigr\} \\
    &\le 2^{-(40 + 16 n + 2^n)}.
  \end{aligned}
  \end{equation}
  \item For every finite subset \(D \subset \Z^2\) and every \(x \in D\), the identical bound holds for the open-boundary Hamiltonian \(H_D\) on \(D\) with torus radius \(r_L(x, y)\) replaced by \(\dist_\infty(x, y)\).
\end{enumerate}
\end{theorem}

The decay in~\eqref{eq:torus-decay} is stretched exponential in distance: at distance \(R = 16^n\), the Green-function bound is \(2^{-10 R^{1/2}}\) and the exceptional probability is \(2^{-(40 + 4 \log_2 R + R^{1/4})}\), both uniform in the inverse temperature \(\beta \ge 0\) and chemical potential \(\mu \in \R\).

\subsection{Absence of Bose--Einstein condensation}\label{subsec:no-odlro}

By Penrose--Onsager~\cite{Penrose1956} and Yang~\cite{Yang1962}, Bose--Einstein condensation (ODLRO) corresponds to a macroscopic eigenvalue of order \(L^2\) in the one-body density matrix \(\rho^{(1)}_{H_L}(\beta_L)\), whose entries equal \(G_{H_L}(\beta_L, \beta_L; x, y)\). Choosing the deterministic scale index \(\ell(L) = \lfloor \log_{256} L \rfloor\) ensures \(16^{\ell(L)} \le L^{1/2}\), so the ball \(B_L(x, 16^{\ell(L)})\) contains at most \(4 L\) sites, while on the localization event at the chosen scale the entries outside the ball are bounded by \(a_{\ell(L)} = 2^{-10 \cdot 4^{\ell(L)}} \le L^{-1}\). Since \(L^2 q_{\ell(L)} \le L^{-2}\) for all \(L \ge 256^8\) (and \(\ell(L) \ge 41\) for \(L \ge 256^{41}\)), Borel--Cantelli yields a full-measure event on which every row sum satisfies
\begin{equation}\label{eq:gershgorin-row}
  \sum_{y \in \Lambda_L} \bigl\lvert \rho^{(1)}_{H_L}(\beta_L)_{x, y} \bigr\rvert
  \le \abs{B_L(x, 16^{\ell(L)})} \cdot 1 + L^2 \cdot L^{-1}
  \le 4 L + L = 5 L
\end{equation}
for all sufficiently large \(L\). Gershgorin's row-sum bound immediately controls every real eigenvalue.

\begin{theorem}[Eigenvalue bound for the one-body density matrix]\label{thm:body-spectrum}
Fix \(W > 0\), \(0 < t \le W/850\), \(\mu \in \R\), and any prescribed sequence \(\beta_L \ge 0\) (\(L \in \Nat\)). Then \(\Prob_W\)-almost surely:
\begin{enumerate}
  \item For all sufficiently large \(L\), every real eigenvalue \(z\) of \(\rho^{(1)}_{H_L}(\beta_L; \omega)\) satisfies \(\abs{z} \le 5 L\).
  \item Consequently, for every \(\varepsilon > 0\), every real eigenvalue \(z\) of \(\rho^{(1)}_{H_L}(\beta_L; \omega)\) satisfies \(\abs{z} \le \varepsilon L^2\) for all sufficiently large \(L\).
\end{enumerate}
\end{theorem}

The inverse-temperature sequence \(\beta_L\) may diverge arbitrarily rapidly with \(L\), provided it is chosen before sampling \(\omega\), and Theorem~\ref{thm:body-spectrum} bounds every eigenvalue of \(\rho^{(1)}_{H_L}(\beta_L; \omega)\) without any assumption on the spatial extent of the corresponding orbital. For comparison, Kerner and Pechmann excluded macroscopic occupation of sufficiently localized orbitals at positive temperature under suitable repulsion hypotheses, both in the one-dimensional Luttinger--Sy model~\cite{Kerner2021} and for hard Poisson obstacles in \(d \ge 2\) in the nonpercolating regime~\cite{Kerner2023}, and Boccato et al.~\cite{Boccato2026} obtained a related exclusion at zero temperature in the higher-dimensional Kac--Luttinger model; such exclusions alone leave open the possibility of macroscopic occupation of an extended orbital.

\section{Quenched Thermodynamics}\label{sec:thermo}

In two dimensions, the disorder-rounding theorem of Aizenman, Greenblatt, and Lebowitz~\cite{Aizenman2012} applies to independent uniform site potentials coupled to \(n_i\), yielding differentiability of the quenched pressure in \(\mu\) at positive and zero temperature and thereby ruling out a first-order jump in density. Establishing a compressible Bose glass, however, requires control of the \emph{second} derivative: here we prove directly that \(0 < P''(\mu) = n'(\mu) < \infty\) throughout \(-W - 4t < \mu < W + 4t\) at strong disorder, and that both spatially averaged local particle-addition and particle-removal spectra reach zero energy.

\subsection{Construction of the limiting pressure}\label{subsec:pressure}

For any \(n \in \Nat\), let \(Q_n = (-16^n, 16^n)^2 \cap \Z^2\) be the open \(\ell^\infty\) square of radius \(16^n\) around the origin \(0 \in \Z^2\). Comparing the occupation at the origin \(\langle n_0 \rangle\) on nested squares \(Q_n \subset Q_{n+1}\) via Theorem~\ref{thm:thermal-cut} and the good-ball susceptibility estimate underlying Theorem~\ref{thm:decay} shows that the disorder-averaged finite-box occupation \(m_n(\beta, \mu) = \E_{Q_n, W}[\langle n_0 \rangle_{\beta, \mu}]\) satisfies \(\abs{m_{n+1}(\beta, \mu) - m_n(\beta, \mu)} \le \mathrm{err}_n\) for \(n \ge 41\), where \(\mathrm{err}_n = a_n + q_n = 2^{-10 \cdot 4^n} + 2^{-(40 + 16 n + 2^n)}\). Hence \(m_n(\beta, \mu)\) is Cauchy uniformly in \((\beta, \mu) \in [0, \infty) \times \R\) and converges to a continuous function \(m_\beta(\mu) \in [0, 1]\). For each fixed \(\beta \ge 0\), approximating centered local occupations on disjoint balls (which are independent under \(\Prob_W\), at a localization error of at most \(2 \mathrm{err}_n\) in disorder-averaged absolute value per endpoint and hence covariance bound \(4 \mathrm{err}_n\) for distant sites) and summing across spatial shells produces an \(O(L^{-2})\) variance bound. Embedding local patches via Proposition~\ref{prop:subgraph-green} and applying Borel--Cantelli together with monotonicity in \(\mu\) then yields a single \(\Prob_W\)-probability-one event on which \(n_L(\beta, \mu; \omega) \to m_\beta(\mu)\) simultaneously for \emph{all} \(\mu \in \R\).

To pass from \(n_L\) to the quenched pressure \(P_L(\beta, \mu; \omega)\) at each fixed \(\beta > 0\), observe that \(\partial_\mu P_L(\beta, \mu; \omega) = n_L(\beta, \mu; \omega)\) holds identically on every finite torus (\(L \ge 1\)), while kinetic-energy monotonicity bounds the partition function between two decoupled diagonal Hamiltonians:
\begin{equation}\label{eq:kinetic-part}
  1 \le Z_L(\beta, \mu; \omega) \le \bigl(1 + \ee^{\beta(\mu + 4t + W)}\bigr)^{L^2}
  \qquad (\forall \omega \in [-W, W]^{\Z^2}).
\end{equation}
Choose any positive sequence \(\delta_n \downarrow 0\) and integrate \(n_L\) upward from the reference point \(\mu_n = \beta^{-1} \log(\beta \delta_n) - W - 4t\), where~\eqref{eq:kinetic-part} forces \(\abs{P_L(\beta, \mu_n; \omega)} \le \delta_n \to 0\); this proves that on the same full-measure event, simultaneously for all \(\mu \in \R\), \(P_L(\beta, \mu; \omega) \to p_\beta(\mu)\) with \(p'_\beta(\mu) = m_\beta(\mu)\). At the lower edge \(\mu = -W - 4t\),~\eqref{eq:kinetic-part} gives \(0 \le p_\beta(-W - 4t) \le \beta^{-1} \to 0\) as \(\beta \to \infty\). Meanwhile, for each fixed finite box \(Q_n\), the zero-temperature limit obtained from the finite-volume spectral decomposition gives \(m_n(\beta, \mu) \to m_n^{(0)}(\mu)\) pointwise for all \(\mu \in \R\); uniformity of the tail error in \(\beta\) then yields \(m_\beta(\mu) \to n(\mu)\) and \(p_\beta(\mu) \to P(\mu) = \int_{-W-4t}^{\mu} n(u)\,\dd u\), with \(n\) continuous on all of \(\R\) and \(P'(\mu) = n(\mu)\) everywhere.

\subsection{Differentiating the disorder average near half filling}\label{subsec:central-comp}

On any finite box \(I\), shifting \(\mu \mapsto \mu + h\) is equivalent to shifting every site potential \(v_i \mapsto v_i - h\). Differentiating the uniform disorder average \(F_\beta(\mu) = \E_{I, W}[G_{H_I}(\beta, \beta; x, x)]\) with respect to \(\mu\) therefore integrates by parts over the disorder cube \([-W, W]^I\), expressing \(\partial_\mu F_\beta(\mu)\) as a sum over all faces \(v_i = \pm W\) of the disorder cube:
\begin{equation}\label{eq:face-deriv}
  \frac{\partial}{\partial \mu} \E_{I, W}\bigl[\langle n_x \rangle\bigr]
  = \frac{1}{2 W} \sum_{i \in I}
    \Bigl(\E_{I \setminus \{i\}, W}\bigl[\langle n_x \rangle \big|_{v_i = -W}\bigr]
    - \E_{I \setminus \{i\}, W}\bigl[\langle n_x \rangle \big|_{v_i = +W}\bigr]\Bigr).
\end{equation}
In the central regime \(\abs{\mu} < W/2\) at \(t/W \le 2^{-64}\), fixing a single site potential at \(v_i = \pm W\) keeps \(\abs{v_i - \mu} > W/2\), so that site is strongly off-resonant. At sufficiently low temperatures \(\beta > 0\) with \(\beta W \ge 32\), the multiscale induction with \(v_i = \pm W\) fixed closes at positive scales with the standard probability and decay bounds, while a specialized scale-zero estimate (with attenuation and failure probability bounded by \(2^{-24}\) each) is substituted separately in the derivative comparison. Combining a uniform modulus of continuity (with \(v_i = \pm W\) fixed) with locally uniform convergence controls the \(\beta \to \infty\) limit of every finite-box derivative and produces a convergent geometric series in box scale around the single-site case \(n = 0\) (where \(Q_0 = \{0\}\) has zero hopping, \(\langle n_0 \rangle|_{v_0 = -W} \to 1\), and \(\langle n_0 \rangle|_{v_0 = +W} \to 0\), giving derivative exactly \(1/(2W)\)).

\begin{theorem}[Quantitative compressibility in the central regime]\label{thm:central-compressibility}
Fix \(W > 0\) and \(0 < t \le W / 2^{64}\).
\begin{enumerate}
  \item For every finite subset \(D \subset \Z^2\) and every \(x \in D\), setting \(F_\beta(\mu) = \E_{D, W}[G_{H_D}(\beta, \beta; x, x)]\), there exist \(f, d : \R \to \R\) such that \(F_\beta(\mu) \to f(\mu)\) as \(\beta \to \infty\) for every \(\mu \in \R\), \(F'_\beta \to d\) locally uniformly on \(\{\mu : \abs{\mu} < W/2\}\), and \(f'(\mu) = d(\mu)\) for all \(\abs{\mu} < W/2\).
  \item There exist \(P, n, \kappa : \R \to \R\) such that \((P, n)\) arises in the order of limits of Section~\ref{subsec:model}, \(n\) is continuous on \(\R\), \(P'(\mu) = n(\mu)\) for all \(\mu \in \R\), and for every \(\mu\) with \(\abs{\mu} < W/2\),
  \begin{equation}\label{eq:central-comp-thm}
  \begin{gathered}
    n'(\mu) = \kappa(\mu) > 0, \qquad
    \left\lvert \kappa(\mu) - \frac{1}{2 W} \right\rvert \le \frac{1}{2048 W}, \\
    \lim_{h \downarrow 0} \kappa_s(P, \mu, n(\mu); h) = \kappa(\mu) \qquad (s = \pm 1).
  \end{gathered}
  \end{equation}
\end{enumerate}
\end{theorem}

The matching of both normalized one-sided second-order Taylor remainders \(\kappa_{\pm 1}(P, \mu, n(\mu); h)\) to \(\kappa(\mu)\) follows from L'H\^opital's rule applied to \(P(\mu + sh) - P(\mu) - s h n(\mu)\) whenever \(P' = n\) globally and \(n'(\mu) = \kappa(\mu)\) exists.

\subsection{Differentiability near the disorder thresholds}\label{subsec:facepin}

Extending differentiability of \(n(\mu)\) to \(0 < t/W \le 1/850\) and to the entire open chemical-potential interval \(-W - 4t < \mu < W + 4t\) (in fact across \(\abs{\mu} < 2W\)) encounters a serious obstacle near \(\mu = \pm W\): fixing \(v_i = \pm W\) can place site \(i\) directly in resonance with \(\mu\), invalidating the elementary off-resonant bound used in Theorem~\ref{thm:central-compressibility}. We overcome this difficulty using a finite-volume thermal double-commutator identity.

For any finite symmetric Hamiltonian \(H = H(v, \mu, J)\) with eigenvalues bounded by \(\abs{e_k} \le D\), any \(\beta \ge 1\), and any real matrix \(X\), writing \(C = [X, H]\) and \(\langle A \rangle = Z^{-1} \Tr[E(\beta) A]\), expanding in the eigenbasis and applying the elementary inequality \((\ee^{-\beta a} + \ee^{-\beta b})(b - a)^2 \le (2 D + 2)(\ee^{-\beta a} - \ee^{-\beta b})(b - a)\) (\(a \le b\)) yields
\begin{equation}\label{eq:double-comm}
  \bigl\langle C C^\top + C^\top C \bigr\rangle
  \le (2 D + 2)\, \bigl\langle C X^\top - X^\top C \bigr\rangle.
\end{equation}
Taking \(X = b_i\) for symmetric zero-diagonal hopping (\(J_{ab} = J_{ba} \ge 0\), \(J_{aa} = 0\), weighted degree \(\le 4t\), and at least one incident bond \(J_{ij} = t\)) yields
\begin{equation}\label{eq:energetic-slack}
  t^2 \le (2 D + 2)\Bigl((v_i - \mu)\bigl(1 - 2\langle n_i \rangle\bigr) + 2 \bigl\langle b_i^\dagger \sum_{j} J_{ij} b_j \bigr\rangle\Bigr).
\end{equation}
Under the same hopping bounds, Cauchy--Schwarz bounds the hopping expectation on the right-hand side by \(4 t a\) for any \(a > 0\) whenever \(\langle n_i \rangle \le a^2\) or \(1 - \langle n_i \rangle \le a^2\). Setting
\begin{equation}\label{eq:slack-param}
  \alpha = \frac{t}{128 (4 W + 5 t + 1)(\abs{I} + 1)},
  \qquad
  \delta = \alpha^2,
\end{equation}
for a site \(i\) incident to a bond of strength \(t\), inequality~\eqref{eq:energetic-slack} yields the one-sided occupation bounds
\begin{equation}\label{eq:dir-slack}
  v_i - \mu \le t \alpha \implies \langle n_i \rangle \ge \delta,
  \qquad
  v_i - \mu \ge -t \alpha \implies 1 - \langle n_i \rangle \ge \delta
\end{equation}
(in particular giving simultaneous lower bounds on both \(\langle n_i \rangle\) and \(1 - \langle n_i \rangle\) near resonance \(\abs{v_i - \mu} \le t \alpha\), with \(\delta\) depending on the box size). Introduce the smaller energy half-width \(h_n = \eta_{n+1} \varepsilon_n\) with \(\varepsilon_n = 2^{-2^n}\). On scales where \(\varepsilon_n \le \delta\) (hence \(h_n \le t \alpha\)) and at low temperatures satisfying \(\beta \ge 1\) and \(\delta \beta h_n \ge 32\), if the total occupation of the unfixed sites increases by at most \(\delta / 2\) across \([\mu - h_n, \mu + h_n]\), then the total particle number increases by at most \(1/2\) across \([\mu - h_n/2, \mu + h_n/2]\). Excluding failure of this occupation bound together with exceptional localization balls away from the fixed site \(i\), decoupling on a ball avoiding \(i\) controls the susceptibility with \(v_i = \pm W\) fixed for all pairs \((x, y)\) at distance \(\dist(x, y) \ge \ell_{n+1} - 1\) (since at least one of the two open scale-\(n\) balls \(B(x, \ell_n)\) or \(B(y, \ell_n)\) avoids \(i\)). This controls the face difference~\eqref{eq:face-deriv} uniformly across \(\abs{\mu} < 2W\); consequently, the zero-temperature box derivatives \(d_n(\mu) = \partial_\mu m_n^{(0)}(\mu)\) (\(n \ge 1\), avoiding the kinks of the isolated site \(Q_0\) at \(\mu = \pm W\)) converge uniformly on \(\{\mu : \abs{\mu} < 2 W\}\) to \(\kappa(\mu) = n'(\mu)\) with error \(\abs{\kappa(\mu) - d_{n+2}(\mu)} \le 2 \varepsilon_n / W\) at large scales.

\subsection{Rare wells near the band edges}\label{subsec:open-comp-gap}

Uniform convergence of \(d_n\) (\(n \ge 1\)) establishes the existence of \(\kappa(\mu) = n'(\mu)\) for all \(\abs{\mu} < 2W\) (in particular throughout \(-W - 4t < \mu < W + 4t\)) and the exact evenness \(\kappa(\mu) = \kappa(-\mu)\) via Proposition~\ref{prop:local-holes}, but does not by itself rule out \(\kappa(\mu) = 0\) near the edges \(\mu \approx \pm(W + 4t)\) where the bare site density of states vanishes and excitations rely on rare multi-site regions (particles in low-potential wells near the lower edge, or holes in high-potential islands near the upper edge).

To prove strict positivity \(\kappa(\mu) > 0\) throughout \(-W - 4t < \mu < W + 4t\), it suffices by symmetry to treat \(-W - 4t < \mu \le 0\). Setting the positive edge margin \(\tau = \min(t, (\mu + 4t + W)/8) > 0\), we work on a finite torus \(I\) of side \(8 \cdot 16^{n+2}\) and specify two separated cells centered at \(p_0, p_1 \in I\), including a compact reference square well whose potentials lie near \(\mu + 4t \ge -W + 8\tau\) inside a high-potential confining barrier (using the isolated-well construction developed in Section~\ref{sec:optics-lower}). Let \(\mathcal P_n = B(p_0, 3 n^2) \cup B(p_1, 3 n^2)\) denote the sites whose potentials are adjusted (so \(\abs{\mathcal P_n} \le 72 n^4\)), and use a grid of \(F + 1\) additive potential shifts per site with \(F = \lceil \ee^{402 n} \rceil\) (so \(\log((F + 1)^{\abs{\mathcal P_n}}) = O(n^5)\)). For every typical disorder realization \(v\) (on an event of probability at least \(1/2\)), there exists a shift \(U_z\) from the \((F + 1)^{\abs{\mathcal P_n}}\) local adjustment grid combined with \(\abs{I} + 1\) uniform background shifts (with amplitudes \(128 j b\), \(b = \ee^{-200 n}\)) such that the translated configuration \(v + U_z\) undergoes a zero-temperature particle-number jump of at least \(1\) across \([\mu - b, \mu + b]\). Counting the translated disorder configurations and taking the limit of the symmetric difference quotient (producing the factor \(4 b\)) yields
\begin{equation}\label{eq:jump-cost-ineq}
  \frac{1}{2}
  \le (F + 1)^{\abs{\mathcal P_n}} (\abs{I} + 1)\, 4 b \sum_{i \in I} d_i,
\end{equation}
where \(d_i = \partial_\mu \E_{I, W}[\langle n_i \rangle_{T = 0}]\) is the disorder-averaged zero-temperature occupation derivative at site \(i \in I\). If \(\kappa(\mu) \le 0\), the uniform finite-volume derivative error bounds every \(d_i\) by \(3 \varepsilon_n / W\) (with \(\varepsilon_n = 2^{-2^n}\) decaying doubly exponentially in \(n\) and overwhelming the \(\ee^{O(n^5)}\) grid multiplicity), making the right-hand side of~\eqref{eq:jump-cost-ineq} strictly less than \(1/2\) at large scales \(n\) and forcing \(\kappa(\mu) > 0\). Once \(\kappa(\mu) > 0\), the global bounds \(0 \le n(\mu) \le 1\) rule out \(n(\mu) \in \{0, 1\}\) because an endpoint extremum would force \(n'(\mu) = 0\).

\begin{theorem}[Positive compressibility throughout the band]\label{thm:open-compressibility}
Fix \(W > 0\) and \(0 < t \le W/850\). There exist \(P, n, \kappa : \R \to \R\) such that \((P, n)\) arises in the order of limits of Section~\ref{subsec:model}, \(n\) is continuous on \(\R\), \(P'(\mu) = n(\mu)\) for all \(\mu \in \R\), and for every \(\mu \in (-W - 4t, W + 4t)\),
\begin{equation}\label{eq:open-comp-thm}
  0 < n(\mu) < 1, \qquad
  n'(\mu) = \kappa(\mu) \in (0, \infty), \qquad
  \lim_{h \downarrow 0} \kappa_s(P, \mu, n(\mu); h) = \kappa(\mu) \quad (s = \pm 1).
\end{equation}
\end{theorem}

\subsection{Gaplessness of charged excitations}\label{subsec:charged-gaps}

We now turn to the spatially averaged local charged correlations~\eqref{eq:charged-corr}. On any finite box \(Q_n\), the finite-volume spectral representation shows that the zero-temperature limit of the disorder-averaged correlator \(\E_{Q_n, W}[G_{H_{Q_n}}(\beta, u; 0, 0)]\) (for particle addition) and \(\E_{Q_n, W}[G_{H_{Q_n}}(\beta, \beta - u; 0, 0)]\) (for removal) is a completely monotone function of imaginary time \(u \ge 0\). Uniform convergence in \(u \ge 0\) as \(n \to \infty\) preserves complete monotonicity and continuity at \(u = 0\); the Bernstein--Hausdorff--Widder theorem therefore yields finite nonnegative spectral measures \(A_\pm\) on \([0, \infty)\) matching the limits of \(C^{(\pm)}_L(\beta, u; \omega)\) in the order of limits of Section~\ref{subsec:model}.

\begin{theorem}[Gapless local charged spectra]\label{thm:charged-gaps}
Fix \(W > 0\) and \(0 < t \le W/850\).
\begin{enumerate}
  \item For every \(\mu \in \R\) and both signs \(\pm\), there exists a finite nonnegative charged spectral measure \(A_\pm\) supported on \([0, \infty)\) in the sense of Section~\ref{subsec:model}.
  \item If \(-W - 4t < \mu < W + 4t\), then every charged spectral measure \(A_\pm\) at \((W, t, \mu)\) satisfies \(A_\pm([0, d)) > 0\) for every \(d > 0\).
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:charged-gaps}(2) converts strict compressibility into a contradiction with any spectral gap \(d > 0\). Suppose \(A_\pm([0, d)) = 0\), so the zero-temperature local correlator satisfies \(c_\pm(u) = \int \ee^{-E u}\,\dd A_\pm(E) \le C \ee^{-d u}\) for all \(u \ge 0\). Since \(n'(\mu) = \kappa(\mu) > 0\), there exists \(a \in (0, d/2]\) with \(n(\mu \pm a) \ne n(\mu)\) (taking \(\mu + a\) for particle addition and \(\mu - a\) for particle removal). On periodic tori of side \(8 \cdot 16^n\), combining thermal particle-number concentration (controlled by Theorem~\ref{thm:four-point}) with chemical-potential reweighting by \(\ee^{a u}\) at \(u_n = n \log(2^{41}) / a\) amplifies the localization error \(\mathrm{err}_n = a_n + q_n = 2^{-10 \cdot 4^n} + 2^{-(40 + 16 n + 2^n)}\) to \(2^{81 n} \mathrm{err}_n \le 2 \cdot 2^{-n}\) (for \(n \ge 41\)), bounding \(\abs{n(\mu \pm a) - n(\mu)}\) by \(O(\mathrm{err}_n + 2^{-16 n} + 2^{-n})\), which vanishes as \(n \to \infty\) and contradicts \(n(\mu \pm a) \ne n(\mu)\). Note that this establishes directly that zero lies in the support of both physical local spectral measures without asserting or denying an atom at \(E = 0\).

\section{Insulating Current Response}\label{sec:optics-upper}

We now analyze both the static Peierls response (helicity modulus and transverse current susceptibility) and the dynamic zero-momentum current response, culminating in vanishing Drude weight, quadratic Matsubara asymptotics, and the cumulative cubic optical upper bound.

\subsection{Response to a Peierls twist}\label{subsec:stiffness}

For any finite graph \(I\), nonnegative hopping matrix \(J\), real link field \(A : I \times I \to \R\), and \(\beta > 0\), consider the Peierls-perturbed Hamiltonian \(H_\theta\) and the free energy \(\mathcal F(\theta) = -\beta^{-1} \log(\RePart\,\Tr\,\ee^{-\beta H_\theta})\) from~\eqref{eq:peierls-H}. Expanding \(\ee^{-\beta H_\theta}\) via Duhamel's formula to second order in \(\theta\) at \(\theta = 0\), the first derivative of \(\Tr\,\ee^{-\beta H_\theta}\) at \(\theta = 0\) is \(\ii \beta \Tr[E(\beta) X(J, A)]\), which is purely imaginary because \(H\) and \(X(J, A)\) are real matrices; hence the real part has vanishing first derivative automatically. Taking the second derivative of the free energy therefore gives the static Kubo response.

\begin{theorem}[Free-energy curvature under a Peierls perturbation]\label{thm:phase-curvature}
Let \(I\) be finite, \(v : I \to \R\), \(\mu \in \R\), \(J_{ij} \ge 0\) for all \(i, j \in I\), \(A : I \times I \to \R\), and \(\beta > 0\). With \(H = H(v, \mu, J)\),
\begin{equation}\label{eq:phase-curvature}
  \left.\frac{\dd^2}{\dd\theta^2} \mathcal F(\theta)\right|_{\theta = 0}
  = \mathcal S(H, \beta; J, A, A)
  = \mathcal K(H, \beta; J, A, A)
    + \int_0^\beta \Pi_H\bigl(\beta, u; X(J, A), X(J, A)\bigr)\,\dd u.
\end{equation}
\end{theorem}

On the periodic torus \(\Lambda_L\), choosing \(A_{ij} = d^{(a)}_{ij} / L\) identifies the helicity modulus \(\Upsilon^{(a)}_L(\beta; \omega)\) with the \(p = 0\) specialization of the area-normalized transverse response \(\chi^{\perp, (a)}_L(\beta, p; \omega)\) in~\eqref{eq:transverse-def}. To prove that both vanish, we apply the local gauge Ward identity on \(\Lambda_L\): for any real site potential \(\phi : \Lambda_L \to \R\), the pure-gradient link field \((\nabla \phi)_{ij} = \phi_i - \phi_j\) can be gauged away by a diagonal unitary, so the static response to a pure gradient vanishes identically. Centered at any reference site \(k \in \Lambda_L\), setting \(\phi_i = d^{(a)}_{ik}\) makes \((\nabla \phi)_{ij} = d^{(a)}_{ij}\) on every bond inside radius \(< L/4\) around \(k\), leaving a difference bounded by
\begin{equation}\label{eq:probe-grad-diff}
  \bigl\lvert d^{(a)}_{ij} \cos\bigl(p\, d^{(\bar a)}_{ik}\bigr) - \bigl(d^{(a)}_{ik} - d^{(a)}_{jk}\bigr) \bigr\rvert
  \le \Bigl(\abs{p} + \frac{12}{L}\Bigr)\bigl(r_L(k, j) + 1\bigr)^2
\end{equation}
on every nearest-neighbor bond \((i, j)\). Because Theorem~\ref{thm:decay} is a fixed-center estimate, a variance estimate and the Borel--Cantelli lemma give an almost-sure bound on the fraction of exceptional centers at each scale. Inserting Theorem~\ref{thm:four-point} and summing the spatial second moment of \(G_{H_L}(\beta, u; k, j)\) on this full-measure event yields a deterministic bound \(\abs{\chi^{\perp, (a)}_L(\beta, p; \omega)} \le C(t)\, \beta\, (\abs{p} + 12/L)\) for all sufficiently large \(L\).

\begin{theorem}[Vanishing static stiffness]\label{thm:static-stiffness}
Fix \(W > 0\), \(0 < t \le W/850\), \(\mu \in \R\), and \(\beta > 0\). Then \(\Prob_W\)-almost surely, for both axes \(a \in \{1, 2\}\),
\begin{equation}\label{eq:static-stiffness}
  \lim_{L \to \infty} \Upsilon^{(a)}_L(\beta; \omega) = 0,
  \qquad
  \lim_{L \to \infty} \chi^{\perp, (a)}_L(\beta, p_L; \omega) = 0
\end{equation}
for every real sequence \(p_L \to 0\).
\end{theorem}

Because the limits are already zero at every fixed \(\beta > 0\), cooling \(\beta \to \infty\) preserves zero static stiffness identically. Notice that~\eqref{eq:static-stiffness} holds simultaneously for all real sequences \(p_L \to 0\) (not merely quantized torus momenta \(2\pi m / L\)) on a single full-measure event at fixed \((\mu, \beta)\).

\subsection{Thermodynamic limit of current correlations}\label{subsec:current-measure}

Applying the decoupling of hopping correlations (Theorem~\ref{thm:two-edge-cut}) together with multiscale decay (Theorem~\ref{thm:decay}) controls the limits of both the per-site diamagnetic term \(k^{(a)}_L(\beta; v^{(L)})\) and the area-normalized total current correlation \(\mathcal J^{(a)}_L(\beta, u; v^{(L)})\) in the order of limits of Section~\ref{subsec:model}.

\begin{theorem}[The limiting current spectral measure]\label{thm:optical-measure}
Fix \(W > 0\), \(0 < t \le W/850\), \(\mu \in \R\), and an axis \(a \in \{1, 2\}\).
\begin{enumerate}
  \item There exist functions \(k(\beta)\), \(c(\beta, u)\), \(C(u)\) and a scalar \(K \in \R\) such that: for every \(\beta \ge 0\), \(k^{(a)}_L(\beta; v^{(L)}) \to k(\beta)\) almost surely as \(L \to \infty\); for every \(u \ge 0\) and \(\beta \ge u\), \(\mathcal J^{(a)}_L(\beta, u; v^{(L)}) \to c(\beta, u)\) almost surely as \(L \to \infty\); and as \(\beta \to \infty\), \(k(\beta) \to K\) and \(c(\beta, u) \to C(u)\) for every \(u \ge 0\).
  \item The limiting diamagnetic term \(K\) and current spectral measure \(R\) along axis \(a\) exist in the sense of Section~\ref{subsec:model} and are unique: if \((K, R)\) and \((K', R')\) both satisfy the limiting relations defined in Section~\ref{subsec:model} at \((W, t, \mu, a)\), then \(K = K'\) and \(R = R'\).
\end{enumerate}
\end{theorem}

The finite-temperature current spectral measures \(A^{(a)}_{L, \beta}\) in~\eqref{eq:current-lines} carry both positive and negative transition energies \(E = e_j - e_i\) weighted by the initial-state Boltzmann factor \(\ee^{-\beta e_i}\); their bilateral Laplace transform equals \(\mathcal J^{(a)}_L(\beta, u)\) for \(u \in [0, \beta]\). Uniformly controlling \(\int (1 + \ee^{-\beta E})\,\dd A^{(a)}_{L, \beta}\) yields compactness of the weighted measures \((1 + \ee^{-\beta E})\,\dd A^{(a)}_{L, \beta}\) on the one-point compactification of \(\R\), extracting subsequential limiting measures \(S_\beta\) as \(L \to \infty\) via convergence against continuous test functions \(f\) satisfying \(f(E) / (1 + \ee^{-\beta E}) \to 0\) as \(\abs{E} \to \infty\). Uniqueness of \(S_\beta\) follows from analytic continuation of the moment-generating function \(z \mapsto \int \ee^{z E}\,\dd S_\beta(E)\) (with \(z = -u\)) on the vertical strip \(\RePart\,z \in (-\beta, 0)\), determined by the accumulating sequence \(z_n = -u_n = -\frac{\beta}{2} - \frac{\beta}{4(n + 1)} \to -\frac{\beta}{2}\). Passing to \(\beta \to \infty\), the uniform positive-time Laplace bounds \(\int \ee^{-E u}\,\dd S_\beta(E) \le C\) suppress all weight on \((-\infty, 0)\), producing a unique finite nonnegative measure \(R\) supported on \([0, \infty)\) such that \(F_\nu(k(\beta), S_\beta) \to F_\nu(K, R)\) for every \(\nu > 0\).

Furthermore, conjugating the Hamiltonian and current operator by the particle--hole involution \(\iota\) of Proposition~\ref{prop:local-holes} flips the sign of the current \(X(J, d^{(a)}) \mapsto -X(J, d^{(a)})\), leaving the quadratic current correlation \(\mathcal J^{(a)}_L\) and the diamagnetic term \(k^{(a)}_L\) invariant under \((v, \mu) \mapsto (-v, -\mu)\).

\begin{proposition}[Particle--hole invariance of optical transport]\label{prop:optical-holes}
Fix \(W > 0\), \(0 < t \le W/850\), \(\mu \in \R\), and \(a \in \{1, 2\}\). If \((K, R)\) satisfies the limiting relations of Section~\ref{subsec:model} at \((W, t, \mu, a)\) and \((K', R')\) satisfies them at \((W, t, -\mu, a)\), then \(K = K'\) and \(R = R'\).
\end{proposition}

\subsection{Dynamic Ward identity}\label{subsec:sum-rules}

To relate the current spectral measure \(R\) to localized density fluctuations, we combine the continuity equation on the torus with the uniform localization bound on connected density--density correlations (Theorem~\ref{thm:four-point}). For each \(x \in \Z^2\) and \(u \ge 0\), form the connected density correlation \(\langle n_x(u) n_0 \rangle_{T = 0} - \langle n_x \rangle_{T = 0} \langle n_0 \rangle_{T = 0}\) in each disorder sample before averaging over disorder, and let \(c_{\mathrm{conn}}^{(0)}(u; x)\) denote its infinite-volume limit. Define the deterministic zero-temperature polarization moment along axis \(a\) as the limit of the sums over \(Q_n\),
\begin{equation}\label{eq:cold-polar}
  P_0(u)
  = \lim_{n \to \infty}\Biggl(-\frac{1}{2} \sum_{x \in Q_n} x_a^2\, c_{\mathrm{conn}}^{(0)}(u; x)\Biggr)
  \qquad (u \ge 0),
\end{equation}
which exists and is uniformly bounded in \(u \ge 0\) by the stretched-exponential decay of Theorem~\ref{thm:decay}. Integrating the dynamic Ward identity twice in imaginary time yields, for every \(u > 0\),
\begin{equation}\label{eq:ramp-ward}
  \int_{[0, \infty)} \frac{1}{u}\left(\frac{u}{E} - \frac{1 - \ee^{-E u}}{E^2}\right) \dd R(E)
  = \frac{K}{2} + \frac{P_0(u) - P_0(0)}{u},
\end{equation}
where the integrand evaluates continuously to \(u / 2\) at \(E = 0\).

Sending \(u \to \infty\) in~\eqref{eq:ramp-ward} has three immediate consequences. First, since the right-hand side converges to \(K / 2 < \infty\) while any point mass \(R(\{0\}) > 0\) contributes \(R(\{0\}) \cdot (u / 2) \to \infty\), one must have \(R(\{0\}) = 0\), so \(R\) is concentrated on \((0, \infty)\) with no atom at zero (zero still belongs to the topological support inside \(-W - 4t < \mu < W + 4t\) by Theorem~\ref{thm:optical-laws}). Second, Fatou's lemma and dominated convergence yield \(E^{-1} \in L^1(R)\) and the exact diamagnetic sum rule \(K = 2 \int_{(0, \infty)} E^{-1}\,\dd R(E)\). Third, substituting \(K\) back into~\eqref{eq:ramp-ward} gives
\begin{equation}\label{eq:drop-identity}
  \int_{(0, \infty)} \frac{1 - \ee^{-E u}}{E^2}\,\dd R(E)
  = P_0(0) - P_0(u) \qquad (u > 0),
\end{equation}
so boundedness of \(P_0(u)\) forces \(E^{-2} \in L^1(R)\). Rewriting the Matsubara response~\eqref{eq:matsubara-def} using the sum rule yields
\begin{equation}\label{eq:matsubara-absorb}
  F_\nu(K, R) = 2 \int_{(0, \infty)} \frac{\nu^2}{E(E^2 + \nu^2)}\,\dd R(E)
  = \frac{2}{\pi} \int_{(0, \infty)} \frac{\nu^2}{E^2 + \nu^2}\,\dd\lambda(E) \qquad (\nu \in \R).
\end{equation}
Since \(\frac{\nu}{E(E^2 + \nu^2)} \le \frac{1}{2 E^2} \in L^1(R)\), dominated convergence immediately forces both \(F_\nu \to 0\) and \(F_\nu / \nu \to 0\) as \(\nu \downarrow 0\).

\begin{theorem}[Optical sum rule]\label{thm:zero-transport}
Fix \(W > 0\), \(0 < t \le W/850\), \(\mu \in \R\), and \(a \in \{1, 2\}\), and let \((K, R)\) be the limiting diamagnetic term and current spectral measure. Then \(R((-\infty, 0]) = 0\), \(E^{-1}, E^{-2} \in L^1(R)\),
\begin{equation}\label{eq:zero-transport}
  K = 2 \int_{(0, \infty)} \frac{\dd R(E)}{E},
  \qquad
  \lim_{\nu \downarrow 0} F_\nu(K, R) = 0,
  \qquad
  \lim_{\nu \downarrow 0} \frac{F_\nu(K, R)}{\nu} = 0.
\end{equation}
\end{theorem}

\subsection{Long-time decay of density correlations}\label{subsec:upper-bound}

Upgrading \(E^{-2} \in L^1(R)\) to \(E^{-3} \in L^1(R)\) and extracting the low-frequency optical upper bound requires proving that \(P_0(u)\) decays integrably as \(u \to \infty\). On any finite box \(Q_{n+1}\) of cardinality \(q = \abs{Q_{n+1}} \le 4 \cdot 16^{2(n+1)}\), the connected density correlation in the grand-canonical zero-temperature limit receives contributions solely from \emph{neutral} excitations within the same particle-number sector as a ground state. For any \(u, E_c > 0\) with \(E_c / u \le W\) and sufficiently large \(\beta\), we average over one site potential within each canonical sector and combine this estimate with uniform disorder translations and the resulting particle-number increments, bounding the disorder expectation of the connected density correlator in the \(\beta \to \infty\) limit by
\begin{equation}\label{eq:neutral-exp-bound}
  \frac{4 E_c}{u} + 2 \ee^{-u E_c} + \frac{4 q^2 E_c}{u W} + \frac{8 (q + 1)^3 E_c}{u W^2}.
\end{equation}
Combining~\eqref{eq:neutral-exp-bound} with the spatial truncation estimate on \(Q_n\) at energy cutoff \(E_c = 2 (\log u) / u\) and scale \(2^n \asymp \log u\) yields
\begin{equation}\label{eq:polar-log-decay}
  \bigl\lvert P_0(u) \bigr\rvert
  \le C_{\mathrm{pol}}(W)\, \frac{(\log u)^{41}}{u^2}
  \qquad (\text{for all sufficiently large } u),
\end{equation}
where \(40\) powers of \(\log u\) come from the fifth power of box volume \(q^5 \le 2^{50 + 40 n}\) and one extra factor of \(\log u\) comes from \(E_c / u = 2 (\log u) / u^2\).

Since \(P_0(u) \to 0\), sending \(u \to \infty\) in~\eqref{eq:drop-identity} identifies \(\int E^{-2}\,\dd R(E) = P_0(0)\) and therefore yields the exact Laplace representation
\begin{equation}\label{eq:polar-laplace}
  P_0(u) = \int_{(0, \infty)} \frac{\ee^{-E u}}{E^2}\,\dd R(E) \qquad (u > 0).
\end{equation}
Integrating~\eqref{eq:polar-laplace} over \(u \in (0, \infty)\) via Fubini's theorem (valid because~\eqref{eq:polar-log-decay} makes \(P_0 \in L^1(0, \infty)\)) proves \(E^{-3} \in L^1(R)\). Dividing~\eqref{eq:matsubara-absorb} by \(\nu^2\) and applying dominated convergence with \(\frac{1}{E(E^2 + \nu^2)} \le \frac{1}{E^3}\) yields the quadratic coefficient in the imaginary-frequency response. Moreover, for any \(B > 0\) and \(r > 0\), every \(E \in (0, B r]\) satisfies \(\pi / E \le (\pi B \ee^B r)\, \ee^{-E/r} / E^2\), so~\eqref{eq:polar-laplace} and~\eqref{eq:polar-log-decay} at \(u = r^{-1}\) directly give the cumulative optical upper bound.

\begin{theorem}[Cubic bound on the integrated optical weight]\label{thm:optical-upper}
Fix \(W > 0\), \(0 < t \le W/850\), \(\mu \in \R\), and \(a \in \{1, 2\}\), and let \((K, R)\) be the limiting diamagnetic term and current spectral measure.
\begin{enumerate}
  \item \(E^{-3} \in L^1(R)\),
  \begin{equation}\label{eq:inverse-cube}
    \lim_{\nu \downarrow 0} \frac{F_\nu(K, R)}{\nu^2} = 2 \int_{(0, \infty)} \frac{\dd R(E)}{E^3},
  \end{equation}
  and if \(K > 0\) then \(2 \int_{(0, \infty)} E^{-3}\,\dd R(E) > 0\).
  \item The positive-frequency optical measure \(\dd\lambda(E) = (\pi / E)\,\dd R(E)\) is finite with total weight \(\lambda((0, \infty)) = \pi K / 2\), satisfies~\eqref{eq:matsubara-absorb} for all \(\nu \in \R\), and for every \(B > 0\) there exists \(C_B > 0\) such that for all sufficiently small \(r > 0\),
  \begin{equation}\label{eq:cumulative-upper}
    \lambda\bigl((0, B r]\bigr) \le C_B\, r^3 \bigl(\log r^{-1}\bigr)^{41}.
  \end{equation}
  In particular, for every \(0 < x < y\) and every \(\delta > 0\), \(\Lambda_{x, y}(r) \le r^{3 - \delta}\) for all sufficiently small \(r > 0\).
\end{enumerate}
\end{theorem}

In the central regime \(0 < t/W \le 2^{-64}\), \(\abs{\mu} < W/2\), the endpoint argument applied to \(0 \le n(\mu) \le 1\) and \(n'(\mu) = \kappa(\mu) > 0\) (Theorem~\ref{thm:central-compressibility}) yields a density strictly between zero and one, \(0 < n(\mu) < 1\), which in turn implies \(K > 0\) by summing nearest-neighbor hopping bounds along a straight lattice segment of length \(2 \cdot 16^n\) (vanishing hopping expectation along axis \(a\) would force \(n(\mu)(1 - n(\mu)) = 0\)). Together with Theorems~\ref{thm:body-spectrum}, \ref{thm:central-compressibility}, \ref{thm:charged-gaps}, \ref{thm:static-stiffness}, \ref{thm:zero-transport}, and~\ref{thm:optical-upper}, this proves the central-regime Bose-glass theorem before invoking the resonant-pair construction of Section~\ref{sec:optics-lower}.

\begin{theorem}[Central-regime Bose glass]\label{thm:central-bg}
Fix \(W > 0\), \(0 < t \le W / 2^{64}\), and \(\abs{\mu} < W/2\). Then clauses (1)--(4) of Theorem~\ref{thm:bose-glass} hold, and on each axis \(a \in \{1, 2\}\) the unique limiting diamagnetic term \(K\) and current spectral measure \(R\) satisfy \(K > 0\), \(R((-\infty, 0]) = 0\), \(E^{-1}, E^{-3} \in L^1(R)\), \(K = 2 \int E^{-1}\,\dd R(E)\), \(0 < 2 \int E^{-3}\,\dd R(E) < \infty\), \(F_\nu(K, R) / \nu^2 \to 2 \int E^{-3}\,\dd R(E)\), and \(F_\nu(K, R) / \nu \to 0\) as \(\nu \downarrow 0\).
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (7.35,5.65);

  \draw[subgray!65,dash dot,line width=0.8pt] (1.10,4.90) -- (7.35,4.90);

  \path[fill=bgbluefill]
    (7.35,5.415) -- (1.10,2.801) -- (1.10,2.154) -- cycle;
  \draw[bgblue,line width=1.25pt] (1.10,2.478) -- (7.35,5.415);
  \draw[bgblue,densely dashed,line width=0.7pt] (1.10,2.801) -- (7.35,5.415);
  \draw[bgblue,densely dashed,line width=0.7pt] (1.10,2.154) -- (7.35,5.415);

  \path[fill=bgpurplefill]
    (7.35,5.239) -- (1.10,1.156) -- (1.10,0.509) -- cycle;
  \draw[bgpurple,line width=1.25pt] (1.10,0.833) -- (7.35,5.239);
  \draw[bgpurple,densely dotted,line width=0.8pt] (1.10,1.156) -- (7.35,5.239);
  \draw[bgpurple,densely dotted,line width=0.8pt] (1.10,0.509) -- (7.35,5.239);

  \node[font=\scriptsize,text=subgray,anchor=west] at (1.92,5.14)
    {Metallic \(\sigma \sim r^0\) (ruled out)};

  \draw[bgblue,line width=1.25pt] (3.42,2.18) -- (3.88,2.18);
  \node[anchor=west,font=\scriptsize,text=bgblue] at (3.94,2.18)
    {\(\bar\sigma_{x,y}(r) = r^{2+o(1)}\)};
  \draw[bgpurple,line width=1.25pt] (3.42,1.66) -- (3.88,1.66);
  \node[anchor=west,font=\scriptsize,text=bgpurple] at (3.94,1.66)
    {\(\Lambda_{x,y}(r) = r^{3+o(1)}\)};
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (3.42,1.22)
    {Upper: \(O(r^3 (\log r^{-1})^{41})\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.19,5.57) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (7.35,5.65);

\foreach \lr/\lbl in {-5/10^{-5}, -4/10^{-4}, -3/10^{-3}, -2/10^{-2}, -1/10^{-1}, 0/1} {
  \pgfmathsetmacro{\tx}{7.35 + 1.25 * \lr}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.6pt] (\tx,5.65) -- (\tx,5.53);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\node[font=\footnotesize] at (4.225,0.22) {Dimensionless frequency scale \(r = \omega / W\)};

\foreach \ly/\lbl in {-16/10^{-16}, -12/10^{-12}, -8/10^{-8}, -4/10^{-4}, 0/1} {
  \pgfmathsetmacro{\ty}{5.65 + 0.29375 * \ly}
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.22,\ty);
  \draw[black,line width=0.6pt] (7.35,\ty) -- (7.23,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\lbl\)};
}
\foreach \ly in {-14, -10, -6, -2} {
  \pgfmathsetmacro{\ty}{5.65 + 0.29375 * \ly}
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.16,\ty);
  \draw[black,line width=0.45pt] (7.35,\ty) -- (7.29,\ty);
}
\node[rotate=90,font=\footnotesize] at (-0.18,3.30) {Optical band observables (log scale)};

\begin{scope}
  \clip (8.85,0.95) rectangle (14.95,5.65);

  \draw[subgray!70,densely dotted,line width=0.8pt] (8.85,5.037) -- (14.95,5.037);
  \node[anchor=south east,font=\scriptsize,text=subgray] at (14.84,5.06) {\(F_\nu / K \to 1\)};

  \draw[bgvermilion,densely dashed,line width=0.95pt]
    (8.85,0.95) -- (12.05,3.737);
  \node[anchor=west,font=\scriptsize,text=bgvermilion] at (11.72,3.16)
    {\((c_0 / K)\nu\) (excluded)};
  \draw[bgvermilion!80,line width=0.55pt,->] (11.70,3.18) -- (11.46,3.22);

  \draw[bgpurple,densely dotted,line width=0.95pt]
    plot[domain=0:0.88,samples=40]
      ({8.85 + 2.0333*\x}, {0.95 + 4.087 * (\x*\x / 0.81)});

  \draw[bgblue,line width=1.4pt]
    plot[domain=0:3.0,samples=70]
      ({8.85 + 2.0333*\x}, {0.95 + 4.087 * (\x*\x / (0.81 + \x*\x))});

  \draw[bgblue,line width=1.4pt] (10.62,2.24) -- (11.08,2.24);
  \node[anchor=west,font=\scriptsize,text=bgblue] at (11.14,2.24) {\(F_\nu(K, R) / K\)};
  \draw[bgpurple,densely dotted,line width=0.95pt] (10.62,1.74) -- (11.08,1.74);
  \node[anchor=west,font=\scriptsize,text=bgpurple] at (11.14,1.74) {\((c/K)\nu^2,\; c = 2\!\int E^{-3}\dd R\)};
  \draw[bgblue,fill=white,line width=0.9pt] (10.85,1.26) circle (2.0pt);
  \node[anchor=west,font=\scriptsize,text=subgray] at (11.14,1.26) {\(D = F_{0+} = 0\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (8.94,5.57) {(b)};
\end{scope}

\draw[black,line width=0.7pt] (8.85,0.95) rectangle (14.95,5.65);
\draw[bgblue,fill=white,line width=0.95pt] (8.85,0.95) circle (2.2pt);

\foreach \nv/\lbl in {0/0, 1/1, 2/2, 3/3} {
  \pgfmathsetmacro{\tx}{8.85 + 2.0333 * \nv}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.6pt] (\tx,5.65) -- (\tx,5.53);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\foreach \nv in {0.5, 1.5, 2.5} {
  \pgfmathsetmacro{\tx}{8.85 + 2.0333 * \nv}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.01);
  \draw[black,line width=0.45pt] (\tx,5.65) -- (\tx,5.59);
}
\node[font=\footnotesize] at (11.90,0.22) {Imaginary frequency \(\nu\) (arbitrary scale)};

\foreach \yv/\lbl in {0/0, 0.5/0.5, 1.0/1.0} {
  \pgfmathsetmacro{\ty}{0.95 + 4.087 * \yv}
  \draw[black,line width=0.6pt] (8.85,\ty) -- (8.97,\ty);
  \draw[black,line width=0.6pt] (14.95,\ty) -- (14.83,\ty);
  \node[left=2pt,font=\scriptsize] at (8.85,\ty) {\(\lbl\)};
}
\foreach \yv in {0.25, 0.75} {
  \pgfmathsetmacro{\ty}{0.95 + 4.087 * \yv}
  \draw[black,line width=0.45pt] (8.85,\ty) -- (8.91,\ty);
  \draw[black,line width=0.45pt] (14.95,\ty) -- (14.89,\ty);
}
\node[rotate=90,font=\footnotesize] at (8.05,3.30) {Normalized response \(F_\nu / K\)};
\end{tikzpicture}
\caption{Schematic low-frequency real- and imaginary-axis optical behavior of the Bose glass. (a)~Log--log diagram with illustrative power-law bounds for any fixed-ratio frequency window \((x W r, y W r)\) (\(0 < x < y\)) as \(r \downarrow 0\): Theorem~\ref{thm:optical-laws} determines the band-integrated optical weight \(\Lambda_{x, y}(r) = r^{3 + o(1)}\) (purple band, bounded above by \(O(r^3 (\log r^{-1})^{41})\) in Theorem~\ref{thm:optical-upper}) and the band-averaged optical conductivity \(\bar\sigma_{x, y}(r) = r^{2 + o(1)}\) (blue band), sharply separated from metallic \(\sigma \sim r^0\) scaling (dash-dotted line). (b)~Schematic profile of the normalized Matsubara response \(F_\nu(K, R) / K\) versus \(\nu > 0\) from~\eqref{eq:matsubara-absorb} (plotted with a single-Lorentzian shape for illustration, whereas the gapless Bose glass has a spectral measure with weight at arbitrarily low positive energies): the Drude intercept vanishes (\(D = F_{0+} = 0\), open circle), \(F_\nu / K\) rises quadratically as \((c / K)\nu^2 + o(\nu^2)\) with \(0 < c = 2 \int E^{-3}\,\dd R < \infty\) (dotted parabola, Theorem~\ref{thm:optical-upper}), lies strictly below any straight line \((c_0 / K)\nu\) of positive slope for all sufficiently small \(\nu > 0\) (dashed vermilion line, excluded as a low-frequency asymptote by Theorem~\ref{thm:zero-transport}), and approaches \(1\) as \(\nu \to \infty\).}
\label{fig:optical-scaling}
\end{figure}

\section{Optical Lower Bounds from Resonant Pairs}\label{sec:optics-lower}

To match the \(O(r^3 (\log r^{-1})^{41})\) cumulative upper bound of Theorem~\ref{thm:optical-upper} with a lower bound \(\Lambda_{x, y}(r) \ge r^{3 + \delta}\) for every \(\delta > 0\) on every fixed-ratio open frequency band \((x W r, y W r)\) (\(0 < x < y\)), we must overcome two genuine many-body difficulties. First, the optical conductivity measure \(\lambda\) is defined from the area-normalized \emph{total} current after the thermodynamic limit \(L \to \infty\) and cooling \(\beta \to \infty\), so local excitations in a finite box could in principle cancel against distant currents or be washed out by order-of-limits errors. Second, even inside an isolated finite box hosting a two-level resonance of energy splitting \(\Delta E \in (x W r, y W r)\), the dipole matrix element between the two eigenstates could suffer destructive interference unless a quantitative lower bound rules out cancellation. We solve these two problems in three steps.

\subsection{A variational estimate for optical absorption}\label{subsec:dipole-transfer}

Fix \(0 < x < y\). Choose a scale factor \(s > 0\) so that the peak \(\log 2 / (s/r)\) of the elementary exponential filter
\begin{equation}\label{eq:bump-filter}
  \phi_r(E) = 4\, \ee^{-E (s / r)} \bigl(1 - \ee^{-E (s / r)}\bigr) \qquad (E \in \R)
\end{equation}
lies strictly inside the open frequency interval \((x W r, y W r)\). Restricted to \(E \ge 0\), \(\phi_r(0) = 0\), \(0 \le \phi_r(E) \le 1\), and outside \((x W r, y W r)\) one has \(\phi_r(E) \le \zeta < 1\) for a constant \(\zeta \in (0, 1)\) independent of \(r > 0\). Expanding \(\phi_r(E)^{m+1}\) binomially gives a finite exponential sum \(\mathcal G = \{(c_j, \tau_j)\}_{j=1}^k\) with \(\tau_j > 0\), \(\sum_{j=1}^k \abs{c_j} = 8^{m+1}\), and
\begin{equation}\label{eq:packet-wave}
  \sum_{j=1}^k c_j\, \ee^{-E \tau_j} = \phi_r(E)^{m+1} \qquad (\forall E \in \R).
\end{equation}
On the nested open squares \(Q_n \subset Q_{n+1}\) of radii \(16^n\) and \(16^{n+1}\), let \(H_{Q_{n+1}}(v)\) be the open-boundary Hamiltonian on \(Q_{n+1}\) and define the first spatial moment of the filtered zero-temperature density correlation along axis \(a \in \{1, 2\}\) by
\begin{equation}\label{eq:box-probe}
  \mathcal D^{(a)}_{\mathcal G, n}(v)
  = \sum_{p \in Q_n} p_a \sum_{j=1}^k c_j \lim_{\beta \to \infty}
    \Pi_{H_{Q_{n+1}}(v)}\bigl(\beta, \tau_j; n_p, n_0\bigr),
\end{equation}
together with the upper bound \(V_n = (4 \cdot 16^{2 n})^2 \ge \abs{Q_n}^2\). Note that the \(\beta \to \infty\) limit in~\eqref{eq:box-probe} exists deterministically for every \(v\) by the finite-volume spectral decomposition.

To bound \(\Lambda_{x, y}(r)\) from below in terms of \(\E_{Q_{n+1}, W}[\mathcal D^{(a)}_{\mathcal G, n}(v)^2]\), form the zero-temperature density Gram matrix \(\Gamma^{(\mathcal G)}_{pq}(v) = \sum_j c_j \lim_{\beta \to \infty} \Pi(\beta, \tau_j; n_p, n_q)\) on a sufficiently large periodic torus \(\Lambda_L\). Because \(\phi_r \ge 0\) on \([0, \infty)\), \(\Gamma^{(\mathcal G)}\) is positive semidefinite, and particle-number conservation together with \(\phi_r(0) = 0\) implies that every row sum of \(\Gamma^{(\mathcal G)}\) vanishes (\(\sum_q \Gamma^{(\mathcal G)}_{pq} = 0\)). Testing \(\Gamma^{(\mathcal G)}\) against the sample-dependent periodic test functions
\begin{equation}\label{eq:periodic-test-waves}
  f^{(1)}_p = \frac{\cos\theta_p}{q_L} + z_p \sin\theta_p,
  \qquad
  f^{(2)}_p = \frac{\sin\theta_p}{q_L} - z_p \cos\theta_p,
\end{equation}
where \(q_L = 2\pi / L\), \(\theta_p = q_L p_a\), and \(z_p\) denotes the local dipole in a box centered at \(p\) divided by \(V_n\), converts nonnegativity of the resulting quadratic form into an upper bound on \(\E[\mathcal D^{(a)}_{\mathcal G, n}(v)^2] / V_n\) in terms of the infinite-volume filtered polarization moment \(\int \phi_r(E)^{m+1} E^{-2}\,\dd R(E)\), up to a localization truncation error controlled by Theorem~\ref{thm:decay}. Splitting the spectral integral between \((x W r, y W r)\) (where \(\phi_r(E) \le 4 (s/r) E\) and \(\phi_r^m \le 1\)) and its complement (where \(\phi_r^m \le \zeta^m\)) produces the quantitative lower bound on \(\Lambda_{x, y}(r)\).

\begin{theorem}[Optical spectral weight from a local density dipole]\label{thm:dipole-lower}
Fix \(W > 0\), \(0 < t \le W/850\), \(\mu \in \R\), \(a \in \{1, 2\}\), and \(0 < x < y\), and let \((K, R)\) be the limiting diamagnetic term and current spectral measure. There exist \(s > 0\) and \(\zeta \in (0, 1)\) such that for every \(r > 0\) and every \(m \in \Nat\), there exist \(k \in \Nat\) and a finite exponential sum \(\mathcal G = \{(c_j, \tau_j)\}_{j=1}^k\) obeying \(\tau_j > 0\), \(\sum_{j=1}^k \abs{c_j} = 8^{m+1}\), and~\eqref{eq:packet-wave}, such that for every \(n \ge 4\) with either \(t \le W / 2^{64}\) or \(n \ge 41\),
\begin{equation}\label{eq:dipole-lower}
  \pi\Biggl(\frac{\E_{Q_{n+1}, W}\bigl[\mathcal D^{(a)}_{\mathcal G, n}(v)^2\bigr]}{V_n}
    - 65\, V_n\, 8^{m+1}\, 2^{-2^n}\Biggr)
  \le \frac{4 s}{r}\Biggl(\Lambda_{x, y}(r) + \zeta^m \frac{\pi K}{2}\Biggr).
\end{equation}
\end{theorem}

Crucially, Theorem~\ref{thm:dipole-lower} depends on the disorder average of the \emph{squared} local dipole rather than its signed expectation, so fluctuations of either sign contribute constructively to \(\Lambda_{x, y}(r)\).

\subsection{Spectral isolation of resonant doublets}\label{subsec:gap-contrast}

Evaluating the left-hand side of~\eqref{eq:dipole-lower} requires three spectral estimates inside \(Q_{n+1}\): a gap above the ground state of the surrounding sites allowing all particle numbers, a gap \(g\) within the chosen particle-number sector separating an isolated two-level resonance from all higher states while ensuring that its transition dipole cannot cancel, and a final small uniform potential shift selecting a unique grand-canonical ground state. Two finite-graph theorems provide the required gap-tail and transition-matrix-element bounds.

First, extending the mean-particle-number variation argument of Section~\ref{subsec:number-test} to cover neutral excitations within the ground-state charge sector yields a probability bound for a small ground-state gap valid on every finite graph.

\begin{theorem}[Probability of a small ground-state gap]\label{thm:finite-gap-tail}
Let \(I\) be finite, \(\mu \in \R\), \(J_{pq} = J_{qp} \ge 0\), \(W > 0\), and \(0 < G \le W\). The probability that \(H(v, \mu, J)\) fails to admit a real orthogonal diagonalization \(H = U \diag(e) U^\top\) possessing a unique ground state \(i \in \cC(I)\) separated by at least \(G\) from every other eigenstate (\(e_j \ge e_i + G\) for all \(j \ne i\)) obeys
\begin{equation}\label{eq:finite-gap-tail}
  \Prob_{I, W}\!\Bigl\{\text{ground-state gap of } H(v, \mu, J) < G\Bigr\}
  \le \abs{I}^2\, \frac{G}{W}.
\end{equation}
\end{theorem}

Second, consider an isolated low-energy doublet \((j, k)\) (\(e_j < e_k\)) lying in a single particle-number sector \(q_k = q_j\), separated by gap \(g > 0\) from all higher states in that sector (\(e_l \ge e_j + g\) for all \(l \notin \{j, k\}\) with \(q_l = q_j\)), with small splitting \(e_k - e_j \le d_{\mathrm{mix}}^2 g\) (\(0 \le d_{\mathrm{mix}} \le 1\)). Because every off-diagonal entry of \(H(v, \mu, J)\) is nonpositive (\(-J_{pq} \le 0\)), taking the entrywise absolute value \(\abs{\psi_k}\) of the excited eigenvector \(\psi_k\) lowers or preserves the Rayleigh quotient \(\langle \abs{\psi_k}, H \abs{\psi_k} \rangle \le e_k\). Projecting \(\abs{\psi_k}\) onto the two-dimensional subspace \(\mathrm{span}\{\psi_j, \psi_k\}\) therefore loses at most \(d_{\mathrm{mix}}^2\) in squared norm. Since any diagonal observable \(F : \cC(I) \to [-C, C]\) takes the same expectation value in \(\abs{\psi_k}\) and in \(\psi_k\), comparing the projected and unprojected expectations bounds the transition matrix element \(A_{jk} = \langle \psi_j, \diag(F)\, \psi_k \rangle\) from below in terms of the diagonal difference \(\abs{A_{kk} - A_{jj}}\) and any local site-occupation transition \(N_{jk} = \langle \psi_j, n_p \psi_k \rangle\).

\begin{theorem}[Transition matrix elements in an isolated doublet]\label{thm:doublet-contrast}
Let \(I\) be finite, \(v : I \to \R\), \(\mu \in \R\), \(J_{pq} \ge 0\) for all \(p, q \in I\), and let \(H(v, \mu, J) = U \diag(e) U^\top\) be a real orthogonal diagonalization in which each column \(i\) has definite particle number \(q_i\). Suppose \(q_k = q_j\), \(e_j < e_k\), \(g > 0\), \(0 \le d_{\mathrm{mix}} \le 1\), \(e_k - e_j \le d_{\mathrm{mix}}^2 g\), and \(e_l \ge e_j + g\) for every \(l \notin \{j, k\}\) with \(q_l = q_j\). Then for every bounded diagonal observable \(F : \cC(I) \to [-C, C]\) (\(C \ge 0\)) and every site \(p \in I\), setting \(A = U^\top \diag(F) U\) and \(N = U^\top n_p U\),
\begin{equation}\label{eq:doublet-contrast}
  (N_{jk})^2\, \bigl\lvert A_{kk} - A_{jj} \bigr\rvert \le 2 \abs{A_{jk}} + 3 d_{\mathrm{mix}} C.
\end{equation}
\end{theorem}

Theorem~\ref{thm:doublet-contrast} is purely algebraic and dimension-free. Applying~\eqref{eq:doublet-contrast} to both the origin occupation \(n_0\) and the local dipole coordinate \(F(m) = \sum_{q \in Q_n} q_a m_q\) with a site \(p\) inside one of the two resonant wells shows that whenever \(3 d_{\mathrm{mix}} C < (N_{jk})^2 \abs{A_{kk} - A_{jj}}\) (ensured in the resonant-pair construction even though \(C\) grows with box size), the transition dipole \(\abs{A_{jk}}\) cannot cancel.

\subsection{Resonant-pair construction}\label{subsec:optical-laws}

By Proposition~\ref{prop:optical-holes}, it suffices to prove the lower bound for \(\mu \in (-W - 4t, 0]\). Fix \(\delta > 0\) and set
\begin{equation}\label{eq:shell-constants}
  d_{\mathrm{exp}} = \min(1, \delta / 3),
  \qquad
  c = \min\!\left(\frac{-\log \zeta}{16},\; \frac{\log 2}{16}\right).
\end{equation}
For \(u = \log(1/r)\) in the dyadic interval \([c \cdot 2^n, 2 c \cdot 2^n]\), choose \(z = \min(d_{\mathrm{exp}}/40, 1/1000)\, u\) so that the accumulated exponential factors remain bounded by \(\ee^{d_{\mathrm{exp}} u}\). The resonant-pair construction inside \(Q_{n+4}\) proceeds through five coordinated steps:
\begin{enumerate}
  \item \emph{Array of isolated potential wells.} Using the positive edge margin \(\tau = \min(t, (\mu + 4t + W)/8) > 0\), set \(j_n = \lfloor n / 8 \rfloor\), \(L = 2^{n - j_n}\), and candidate spacing \(M = 8 \cdot 16^{j_n}\). Inside \(Q_{n+3}\), place a reference square well together with \(L\) compact square-well candidates at distances \((\ell + 1) M\) (\(0 \le \ell < L\)) along axis \(a\), each surrounded by high-potential confining barriers. Hard-core exclusion turns a lower bound on the one-particle energy inside each well into an energy penalty linear in excess particle number, isolating the \(0\)- and \(1\)-particle levels of each well. Selecting the first index \(\ell\) along the \(L\) candidates at which the adjacent-sector annihilation matrix element \(\rho_p = \abs{\langle \psi_i, b_p \psi_j \rangle}\) (\(q_i = q\), \(q_j = q + 1\)) is at most the prescribed threshold fixes the resonant pair.
  \item \emph{Opening a gap in the surrounding system.} To open a gap in the surrounding sites even after imposing barrier constraints, telescope the changes in mean particle number over at most \(\abs{I} + 1\) equally spaced uniform potential shifts. By monotonicity of the total particle number \(0 \le N \le \abs{I}\), at least one shift has zero-temperature particle-number variation strictly below \(1\), and the deterministic isolation lemma underlying Theorem~\ref{thm:finite-gap-tail} directly produces a unique ground state of the surrounding sites with a full Fock-space gap at least \(G\), incurring only a polynomial multiplicity factor.
  \item \emph{Tuning the doublet splitting.} The decoupled wells furnish four reference product states (neither well occupied, first occupied, second occupied, both occupied); restoring particle-number-conserving hopping across the separating barrier hybridizes the two one-particle configurations. Tracking \(\rho_p = \abs{\langle \psi_i, b_p \psi_j \rangle}\) between states in neighboring particle-number sectors controls the remainder relative to \(\rho_p\), permitting derivative bounds on \(\log \abs{\rho_p}\) and \(\log \abs{\rho_p \Delta}\) even when \(\rho_p\) is exponentially small. This tunes the doublet splitting \(\Delta = e_k - e_j\) into a neighborhood of the maximum of \(\phi_r(E)^{2^n + 1}\) while preserving the gap \(g\) above \(e_j\) to all higher states in the same particle-number sector and selecting a unique grand-canonical ground state via a small uniform chemical shift.
  \item \emph{Disorder average of the squared dipole.} Starting from a typical disorder event of probability at least \(1/2\), a finite grid of additive adjustments to the barrier potentials, background shifts, candidate indices, and small shifts of one site potential and of the entire potential configuration (total grid cardinality at most \(\ee^{2 u + 10 z}\)) maps every typical configuration \(v\) to a shifted configuration \(v + U\) hosting a tuned doublet to which Theorem~\ref{thm:doublet-contrast} applies, guaranteeing \(\abs{\mathcal D^{(a)}_{\mathcal G, n+3}(v + U)} \ge \frac{1}{32} \ee^{-7 z}\). Summing over the translated configurations gives
  \begin{equation}\label{eq:signal-intermediate}
    \E_{Q_{n+4}, W}\bigl[\mathcal D^{(a)}_{\mathcal G, n+3}(v)^2\bigr]
    \ge \frac{\ee^{-(2 u + 24 z)}}{2048},
  \end{equation}
  which, upon absorbing the constant \(2048\) using \(40 z \le d_{\mathrm{exp}} u\), gives
  \begin{equation}\label{eq:signal-lower}
    \E_{Q_{n+4}, W}\bigl[\mathcal D^{(a)}_{\mathcal G, n+3}(v)^2\bigr]
    \ge \ee^{-(2 + d_{\mathrm{exp}}) u}
  \end{equation}
  uniformly across \([c \cdot 2^n, 2 c \cdot 2^n]\) for all sufficiently large \(n\).
  \item \emph{Determination of the optical exponents.} Inserting~\eqref{eq:signal-lower} into Theorem~\ref{thm:dipole-lower} with \(m = 2^n\) and \(r = \ee^{-u}\), the choice of \(c\) in~\eqref{eq:shell-constants} ensures that the two error terms before multiplication by volume factors obey \(\zeta^{2^n} \le r^8\) and \(8^{2^n + 1} 2^{-2^{n+3}} \le r^8\) across the entire interval \([c \cdot 2^n, 2 c \cdot 2^n]\). Absorbing the remaining volume factor \(65 V_{n+3}\) and constants into an additional exponential factor then yields
  \begin{equation}\label{eq:squeeze-final}
    \Lambda_{x, y}(r) \ge r^3 \ee^{-3 d_{\mathrm{exp}} u} \ge r^{3 + \delta}
  \end{equation}
  for all sufficiently small \(r > 0\). Since \(0 < \Lambda_{1, 2}(r) \le \lambda((0, \infty)) = \pi K / 2\), this simultaneously proves \(K > 0\) throughout \(-W - 4t < \mu < W + 4t\) without needing the preceding argument along a lattice segment.
\end{enumerate}

Combining the lower bound \(\Lambda_{x, y}(r) \ge r^{3 + \delta}\) with the upper bound \(\Lambda_{x, y}(r) \le r^{3 - \delta}\) from Theorem~\ref{thm:optical-upper} and dividing by the band width \((y - x) W r\) establishes the exact logarithmic band exponents.

\begin{theorem}[Low-frequency optical scaling laws]\label{thm:optical-laws}
Fix \(W > 0\), \(0 < t \le W/850\), \(-W - 4t < \mu < W + 4t\), and an axis \(a \in \{1, 2\}\). Then the unique limiting diamagnetic term \(K\) and current spectral measure \(R\) satisfy \(K > 0\), and for every \(0 < x < y\),
\begin{equation}\label{eq:optical-laws}
\begin{gathered}
  \Lambda_{x, y}(r) > 0 \qquad (\text{for all sufficiently small } r > 0), \\
  \lim_{r \downarrow 0} \frac{\log \Lambda_{x, y}(r)}{\log r} = 3,
  \qquad
  \lim_{r \downarrow 0} \frac{\log \bar\sigma_{x, y}(r)}{\log r} = 2.
\end{gathered}
\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:bose-glass}]
Clause~(1) is given by Theorem~\ref{thm:open-compressibility}, clause~(2) by Theorem~\ref{thm:charged-gaps}, clause~(3) by Theorem~\ref{thm:body-spectrum}, and clause~(4) by Theorem~\ref{thm:static-stiffness}. For clause~(5), Theorem~\ref{thm:optical-laws} provides the unique pair \((K, R)\) with \(K > 0\) and the open-band scaling limits~\eqref{eq:main-optical-exp}; Theorem~\ref{thm:zero-transport} establishes \(R((-\infty, 0]) = 0\), \(E^{-1} \in L^1(R)\), the sum rule \(K = 2 \int E^{-1}\,\dd R(E)\), \(D = \lim_{\nu \downarrow 0} F_\nu = 0\), and \(\lim_{\nu \downarrow 0} F_\nu / \nu = 0\) (which immediately excludes any constant \(c > 0\) satisfying \(F_\nu / \nu \ge c\) for all sufficiently small \(\nu > 0\)); and Theorem~\ref{thm:optical-upper} establishes \(E^{-3} \in L^1(R)\), \(0 < 2 \int E^{-3}\,\dd R(E) < \infty\) (since \(K > 0\)), the quadratic expansion \(F_\nu / \nu^2 \to 2 \int E^{-3}\,\dd R(E)\), and \(\lambda((0, \infty)) = \pi K / 2\).
\end{proof}

\section{Discussion}\label{sec:discussion}

\subsection{Physical interpretation}\label{subsec:phys-context}

Theorem~\ref{thm:bose-glass} realizes the Bose glass of Fisher, Weichman, Grinstein, and Fisher~\cite{Fisher1989} unconditionally in a genuinely interacting two-dimensional lattice model. Whereas the clean half-filled model exhibits ground-state off-diagonal long-range order~\cite{Kennedy1988}, independent uniform site potentials of strength \(W \ge 850 t\) eliminate Bose--Einstein condensation along every prescribed sequence of inverse temperatures and force the static superfluid stiffness to vanish in the thermodynamic limit at each fixed positive temperature, while cooling after the thermodynamic limit yields a compressible phase with gapless particle and hole spectra throughout \(-W - 4t < \mu < W + 4t\).

Two structural features of the dynamical transport results merit emphasis:
\begin{itemize}
  \item \emph{Absence of linear imaginary-frequency response.} Theorem~\ref{thm:bose-glass}(5) establishes \(F_\nu = c \nu^2 + o(\nu^2)\) with \(c = 2 \int E^{-3}\,\dd R(E) \in (0, \infty)\) (physically corresponding to a finite zero-temperature static dielectric polarizability), so \(F_\nu / \nu \to 0\) as \(\nu \downarrow 0\). This excludes any positive linear lower bound on the zero-temperature imaginary-frequency response without assuming a Lebesgue density for the optical measure.
  \item \emph{Resonant pairs and the optical exponent.} The isolated doublets constructed in Section~\ref{sec:optics-lower} implement Mott's resonant-pair mechanism~\cite{Mott1968,Mott1970} within a fixed particle-number sector, with Theorem~\ref{thm:doublet-contrast} preventing destructive cancellation of the transition dipole. Combined with the cumulative upper bound of Theorem~\ref{thm:optical-upper}, the resulting lower bound establishes \(\bar\sigma_{x, y}(r) = r^{2 + o(1)}\) for every fixed \(0 < x < y\). A quadratic dissipative response also appears in the functional renormalization-group analysis of a one-dimensional Bose glass by Dupuis and Daviet~\cite{Dupuis2020}; in a different temperature regime, Gopalakrishnan et al.~\cite{Gopalakrishnan2015} argued that resonances between many-body configurations yield a disorder-dependent conductivity exponent approaching \(2\) deep in the high-temperature localized phase, whereas our exponent governs the zero-temperature band-averaged optical conductivity.
\end{itemize}

These predictions also provide a theoretical benchmark for related experimental platforms exhibiting Bose-glass phenomenology: ultracold bosonic atoms in disordered or quasiperiodic optical lattices (spanning one-dimensional bichromatic lattices~\cite{Fallani2007}, three-dimensional speckle and disordered Hubbard systems~\cite{Pasienski2010,Meldgin2016}, and two-dimensional weakly interacting optical quasicrystals~\cite{Yu2024}), where future realizations of deep two-dimensional disordered lattices combined with quantum gas microscopy and Bragg or lattice-modulation spectroscopy could probe compressibility, single-particle coherence, and low-frequency optical weight; and chemically doped quantum magnets such as Br-doped DTN~\cite{Yu2012} (a spin-\(1\) compound with three-dimensional couplings), where magnetization, susceptibility, and specific-heat measurements directly probe Bose-glass thermodynamics via the boson--spin correspondence~\cite{Matsubara1956}.

\subsection{Open problems}\label{subsec:open-problems}

Several physically important extensions remain open:
\begin{enumerate}
  \item \emph{Sharper real-frequency asymptotics.} Theorem~\ref{thm:optical-laws} governs the band-integrated optical weight \(\lambda((x W r, y W r))\) and band-averaged conductivity \(\bar\sigma_{x, y}(r)\) over open intervals \((x W r, y W r)\). We make no claim regarding absolute continuity of the limiting measure \(\lambda\) with respect to Lebesgue measure, existence of a density of the optical conductivity measure with respect to frequency, or identification of the exact power of \(\log(1/r)\) (in particular, sharpening the exponent \(41\) in~\eqref{eq:cumulative-upper} toward the Mott value \(d + 1 = 3\)).
  \item \emph{Positive-temperature DC transport.} Carleo et al.~\cite{Carleo2013} found numerical evidence for thermally activated conductance by analytically continuing finite-temperature current correlations in a two-dimensional continuum Bose gas with correlated disorder. In our lattice model, all optical limits in Theorem~\ref{thm:bose-glass}(5) send \(L \to \infty\) first, then \(\beta \to \infty\), and finally \(\nu \downarrow 0\) or \(r \downarrow 0\); whether fixed-positive-temperature DC transport (taking \(\omega \downarrow 0\) \emph{before} \(\beta \to \infty\)) vanishes or becomes nonzero in two dimensions remains an open problem.
  \item \emph{Extensions of the model.} Our proofs rely on the hard-core constraint \(n_i \in \{0, 1\}\) (so the finite-graph switching inequalities and particle--hole symmetry hold without sign problems), on the open chemical-potential interval \(-W - 4t < \mu < W + 4t\) (excluding the exact endpoints \(\mu = \pm(W + 4t)\)), and on the strong-disorder threshold \(t/W \le 1/850\). Extending rigorous Bose-glass and optical-scaling theorems to finite soft-core Hubbard repulsion \(U < \infty\), to non-uniform disorder distributions, and to the Bose-glass-to-superfluid quantum phase transition at larger \(t/W\) remains a major challenge for mathematical physics.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 31 public theorems underlying Theorems~\ref{thm:bose-glass}--\ref{thm:optical-laws} and Propositions~\ref{prop:local-holes}, \ref{prop:subgraph-green}, and~\ref{prop:optical-holes} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the Lake package \code{bm_dirty_bh} of the companion Apache-2.0 standalone repository \code{bm-dirty-bh-lean} (revision \code{72d1cd1}, publicly available at \url{https://github.com/takkyu2/bm-dirty-bh-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25768960}). No external theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point computation or external data file enters any proof.

\subsection{Declaration concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (858 physical lines, 46,513 bytes) imports only \code{Mathlib}, shares its public definition preamble verbatim with the eleven specification modules \code{DirtyBH/Statement.lean} through \code{DirtyBH/Probe.lean}, and places one private statement-only postulate \code{private axiom spec_*} of exact target type at each of the 31 comparison slots listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (400 physical lines, 24,339 bytes) imports no part of \code{Challenge.lean} and proves all 31 targets across 403 project modules (\code{Solution.lean} and 402 modules under \code{DirtyBH/}), with zero unused modules, zero \code{sorry} placeholders, and exclusive dependence on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}. Across the standalone repository (430 files totaling 1,779,964 bytes, or 1.70~MiB, excluding \code{.git} and \code{.lake}), there are 405 Lean source files, every file beginning with a \code{module} header, totaling 36,664 physical lines, with the longest file being \code{Challenge.lean} at 858 lines.

Table~\ref{tab:concordance} lists the exact one-to-one correspondence between all 31 comparison targets in \code{Challenge.lean} / \code{Solution.lean} and the results in this paper. Table~\ref{tab:spec-concordance} maps all specification definitions to their Lean names, and Table~\ref{tab:module-groups} summarizes all 405 Lean modules by namespace.

\begin{table}[htbp]
\centering\scriptsize
\caption{One-to-one concordance between all 31 public comparison targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{DirtyBH}) and the theorems and propositions in this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{DirtyBH.*}) & Manuscript result & Primary proof modules (\code{DirtyBH/*})\\
\midrule
1 & \code{local_holes} & Prop.~\ref{prop:local-holes} & \code{Conjugation}\\
2 & \code{thermal_cut} & Thm.~\ref{thm:thermal-cut} & \code{Wire}, \code{Switch}, \code{ArcsHeat}, \code{Cut}\\
3 & \code{susceptibility_cut} & Thm.~\ref{thm:susc-cut} & \code{Cut}, \code{Wrap}\\
4 & \code{subgraph_green} & Prop.~\ref{prop:subgraph-green} & \code{Split}, \code{Factor}\\
5 & \code{number_test} & Thm.~\ref{thm:number-test} & \code{HardCore}, \code{Schwarz}, \code{Number}, \code{Tilt}\\
6 & \code{susceptibility_tail} & Cor.~\ref{cor:susc-tail} & \code{Mean}, \code{Law}, \code{Averaging}\\
7 & \code{torus_decay} & Thm.~\ref{thm:decay}(1) & \code{SchurSolve}, \code{BarrierCut}, \code{Bridge}, \code{Launch}, \code{Boxes}\\
8 & \code{lattice_decay} & Thm.~\ref{thm:decay}(2) & \code{SchurSolve}, \code{BarrierCut}, \code{Bridge}, \code{Launch}, \code{Boxes}\\
9 & \code{body_spectrum} & Thm.~\ref{thm:body-spectrum}(1) & \code{Samples}, \code{Rows}\\
10 & \code{absence_of_odlro} & Thm.~\ref{thm:body-spectrum}(2) & \code{Samples}, \code{Rows}\\
11 & \code{finite_cooling} & Thm.~\ref{thm:central-compressibility}(1) & \code{Variation}, \code{Face}, \code{Pinned}, \code{Cold}, \code{Uniform}\\
12 & \code{central_compressibility} & Thm.~\ref{thm:central-compressibility}(2) & \code{Series}, \code{Slope}, \code{Kinetic}, \code{Primitive}, \code{Curvature}\\
13 & \code{four_point} & Thm.~\ref{thm:four-point} & \code{Quad}\\
14 & \code{charged_spectra} & Thm.~\ref{thm:charged-gaps}(1) & \code{Spatial}, \code{BulkSource}, \code{Moment}, \code{Laplace}, \code{Charged}\\
15 & \code{both_gaps_zero} & Thm.~\ref{thm:charged-gaps}(2) & \code{Variance}, \code{Reweight}, \code{CompareSource}, \code{Gap}, \code{Charged}\\
16 & \code{phase_curvature} & Thm.~\ref{thm:phase-curvature} & \code{CExp}, \code{PhaseVar}, \code{Kubo}\\
17 & \code{static_stiffness} & Thm.~\ref{thm:static-stiffness} & \code{Ward}, \code{TorusResponse}, \code{Weighted}, \code{StaticBound}\\
18 & \code{two_edge_cut} & Thm.~\ref{thm:two-edge-cut} & \code{Wick}, \code{CrossFour}, \code{MarkEdges}, \code{Leak}\\
19 & \code{current_limits} & Thm.~\ref{thm:optical-measure}(1) & \code{EmbedPair}, \code{PatchMean}, \code{CurrentTail}, \code{CurrentLimit}\\
20 & \code{optical_measure} & Thm.~\ref{thm:optical-measure}(2) & \code{Ultralimit}, \code{Strip}, \code{StripLimit}, \code{ThermalJ}, \code{OpticalLaw}\\
21 & \code{zero_transport} & Thm.~\ref{thm:zero-transport} & \code{DynamicWard}, \code{Polarization}, \code{Arch}, \code{SumRule}, \code{Inverse}\\
22 & \code{inverse_cube} & Thm.~\ref{thm:optical-upper}(1) & \code{NeutralCost}, \code{ColdTail}, \code{TimeCost}, \code{LogDecay}, \code{Cubic}\\
23 & \code{central_bose_glass} & Thm.~\ref{thm:central-bg} & Namespace \code{DirtyBH.Mobility} (\code{Ray}, \code{ConductiveWeight}); \code{Primitive}, \code{Slope}, \code{Curvature}, \code{Charged} (\code{Charge.gapless}); targets 10, 14, 17, 20--22\\
24 & \code{optical_upper} & Thm.~\ref{thm:optical-upper}(2) & \code{OpticalMass} (definitions in \code{Window}; consumed in \code{Exponents})\\
25 & \code{dipole_lower} & Thm.~\ref{thm:dipole-lower} & \code{Packet}, \code{Gram}, \code{TestWave}, \code{DipoleMean}, \code{FilterBand}, \code{Transfer}\\
26 & \code{optical_holes} & Prop.~\ref{prop:optical-holes} & \code{Conjugation}, \code{HoleMean}, \code{HoleOptics}\\
27 & \code{finite_gap_tail} & Thm.~\ref{thm:finite-gap-tail} & \code{Word}, \code{Resolve}, \code{DefectSwap}, \code{FullGap}, \code{Isolation}, \code{GapTail}\\
28 & \code{doublet_contrast} & Thm.~\ref{thm:doublet-contrast} & \code{Ket}, \code{Rayleigh}, \code{DiagonalPlane}, \code{PlaneBound}, \code{Contrast}\\
29 & \code{optical_laws} & Thm.~\ref{thm:optical-laws} & \code{Chamber}, \code{Quartet}, \code{Spacing}, \code{Relative}, \code{Tune}, \code{Sweep}, \code{ResonantSignal}, \code{Signal}\\
30 & \code{open_compressibility} & Thm.~\ref{thm:open-compressibility} & \code{ThermalMoment}, \code{PinForce}, \code{PinSlope}, \code{JumpWell}, \code{JumpLimit}, \code{JumpLaw}\\
31 & \code{bose_glass} & Thm.~\ref{thm:bose-glass} & Root \code{Solution.lean} assembling targets 10, 14--15, 17, 21--22, 24, 29--30 (with \(5L\) and uniqueness from targets 9 and 20)\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\caption{Correspondence between mathematical objects in Sections~\ref{sec:intro}--\ref{sec:optics-lower} and public specification definitions in \code{Challenge.lean} (verbatim across \code{DirtyBH/Statement.lean} through \code{DirtyBH/Probe.lean}).}
\label{tab:spec-concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section / equation & Mathematical object & Lean declarations (\code{DirtyBH.*})\\
\midrule
Secs.~\ref{subsec:model}, \ref{subsec:ph-conj}, \ref{subsec:green-cut}; \eqref{eq:ham-general}, \eqref{eq:green-susc}, \eqref{eq:local-holes}, \eqref{eq:cut-hopping} & Occupation basis, \(b_i\), \(n_i\), \(\iota\), \(H\), \(J|_D\), \(E(u)\), \(Z\), \(G_H\), \(X_H\) & \code{Conf}, \code{Mat}, \code{lower}, \code{pop}, \code{diagE}, \code{holes}, \code{hop}, \code{ham}, \code{restrictJ}, \code{heat}, \code{part}, \code{rawG}, \code{green}, \code{susc}\\
Sec.~\ref{subsec:model}, \eqref{eq:torus-bond}, \eqref{eq:onebody} & \(\Z^2\), \(\Lambda_L\), \(\Prob_W\), \(\rho^{(1)}_{H_L}\) & \code{Site}, \code{Torus}, \code{law}, \code{sample}, \code{circ}, \code{radius}, \code{bond}, \code{gridDist}, \code{gridBond}, \code{periodic}, \code{latticeBox}, \code{quenched}, \code{place}, \code{window}, \code{oneBody}, \code{sampleBody}\\
Sec.~\ref{subsec:model}, \eqref{eq:pressure-occ}--\eqref{eq:charged-corr} & \(P_L\), \(n_L\), thermodynamic order, \(\kappa_s\), \(C^{(\pm)}_L\), \(A_\pm\) & \code{pressureL}, \code{occupationL}, \code{thermodynamic}, \code{curvature}, \code{chargedL}, \code{typical}, \code{chargedSpectrum}\\
Sec.~\ref{subsec:model}, \eqref{eq:peierls-H}--\eqref{eq:transverse-def} & \(H_\theta\), \(\mathcal F\), \(X\), \(\mathcal K\), \(\Pi_H\), \(\mathcal S\), \(d^{(a)}_{ij}\), \(\Upsilon^{(a)}_L\), \(\chi^{\perp,(a)}_L\) & \code{complexify}, \code{phased}, \code{freePhase}, \code{flow}, \code{contact}, \code{paired}, \code{static}, \code{axis}, \code{direction}, \code{twist}, \code{helicity}, \code{transverse}\\
Sec.~\ref{subsec:model}, \eqref{eq:current-corr}--\eqref{eq:optical-band-def} & \(k^{(a)}_L\), \(\mathcal J^{(a)}_L\), \(A^{(a)}_{L,\beta}\), \(F_\nu\), \((K, R)\), \(\lambda\), \(\Lambda_{x,y}\), \(\bar\sigma_{x,y}\) & \code{dia}, \code{current}, \code{currentLines}, \code{kernelJ}, \code{matsubara}, \code{transport}, \code{optical}, \code{band}, \code{conductivity}\\
Sec.~\ref{subsec:dipole-transfer}, \eqref{eq:box-probe} & Nested squares \(Q_n\), local dipole \(\mathcal D^{(a)}_{\mathcal G,n}\), \(V_n\) & \code{probeSquare}, \code{ProbeBox}, \code{inProbe}, \code{boxProbe}, \code{probeVolume}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\caption{Namespace inventory of all 405 Lean 4 \code{module} files (36,664 physical lines) in \code{bm-dirty-bh-lean}.}
\label{tab:module-groups}
\begin{tabularx}{\linewidth}{@{}lrr>{\raggedright\arraybackslash}X@{}}
\toprule
Namespace group & Files & Lines & Mathematical role\\
\midrule
Top-level & 3 & 1,324 & \code{Challenge.lean} (858 lines), \code{Solution.lean} (400 lines), \code{Axioms.lean} (66 lines)\\
\code{DirtyBH} & 13 & 506 & Specification preamble (11 modules), \code{Conjugation.lean}, \code{Grid.lean}\\
\code{DirtyBH.Wire} & 28 & 3,081 & Two-replica occupation space, Duhamel decoupling, four-point and two-hop inequalities\\
\code{DirtyBH.Block} & 3 & 281 & Disconnected exterior factorization (\code{Split}, \code{Factor}, \code{EmbedPair})\\
\code{DirtyBH.HC} & 8 & 761 & Fugacity shift, thermal particle-number fluctuation criterion, full-box susceptibility tail\\
\code{DirtyBH.Barrier} & 34 & 2,707 & Scalar Schur elimination, percolation contours, rescaling to \(n = 41\) for \(t/W \le 1/850\)\\
\code{DirtyBH.Scale} & 9 & 1,015 & 16-fold multiscale induction, Borel--Cantelli sampling, Gershgorin spectral bound\\
\code{DirtyBH.Pressure} & 23 & 2,858 & Quenched pressure, occupation cooling, central boundary-face differentiation, second-difference limits\\
\code{DirtyBH.FacePin} & 12 & 1,308 & Thermal double-commutator occupancy bounds, uniform face derivatives on \(\abs{\mu} < 2W\)\\
\code{DirtyBH.Jump} & 7 & 612 & Rare-well particle-number jumps and particle--hole evenness for \(\kappa(\mu) > 0\) on \((-W-4t, W+4t)\)\\
\code{DirtyBH.Spectral} & 7 & 655 & Complete monotonicity, ultralimit measures, holomorphic-strip Laplace uniqueness\\
\code{DirtyBH.Charge} & 12 & 1,426 & Local charged spectral measures and chemical-potential reweighting gap proof\\
\code{DirtyBH.Optics} & 38 & 4,093 & Peierls second derivative, Ward identities, static stiffness, current measure, sum rule, optical upper bound\\
\code{DirtyBH.Neutral} & 15 & 1,543 & Canonical-sector neutral-excitation estimates giving \(O(u^{-2}(\log u)^{41})\) polarization decay\\
\code{DirtyBH.Mobility} & 8 & 796 & Lattice-line hopping-chain bound for \(K > 0\) in the central regime\\
\code{DirtyBH.Hole} & 2 & 169 & Particle--hole transformation of occupations and invariance of zero-temperature optical transport\\
\code{DirtyBH.Band} & 17 & 1,592 & Exponential spectral filters, periodic variational dipole transfer, matching optical exponents\\
\code{DirtyBH.Res} & 166 & 11,937 & Finite-volume ground-state gap tail, transition-dipole bound, resonant-pair lower bound across the band\\
\midrule
\textbf{Total} & \textbf{405} & \textbf{36,664} & Complete standalone specification, proof closure, and axiom check\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record}\label{subsec:verif-record}

As documented in \code{docs/Verification.md} of \code{bm-dirty-bh-lean}, clean single-pass mechanical verification was executed on 2026-12-28 UTC (06:10:49 to 06:28:19 UTC) on a dedicated \code{x86_64} Linux host (Python~3.12.3, \code{bubblewrap 0.12.0}, single-threaded Lean workers) starting from a fresh checkout containing zero prior project build artifacts and only the nine pinned public Mathlib~v4.36.0 dependency repositories:
\begin{enumerate}
  \item \emph{Clean build and static audits (\code{VERIFY_JOBS=2 bash scripts/clean.sh}):} compiled all 404 build modules across \code{Solution} and \code{Challenge} in 840.54~s (19,059 Lake jobs, 0 errors, 0 warnings, largest child RSS 3,366,860~KiB, sampled tree peak RSS 4,412,784~KiB); verified all 405 \code{module} headers, file caps, verbatim preamble agreement between \code{Challenge.lean} and \code{DirtyBH/Statement.lean}--\code{Probe.lean}, 31 exact theorem slot matches, 0 forbidden primitives, and verbatim Apache-2.0 \code{LICENSE} (SHA-256 \code{cfc7749b96f63bd3...}); audited all nine pinned dependency repositories with \code{Challenge} \code{trust_level: high}; and checked \code{Axioms.lean} (2.06~s), confirming all 31 \texttt{\#check} types and all 31 \texttt{\#print axioms} outputs use exclusively \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel Lake Comparator replay (\code{scripts/compare.sh}):} confirmed that the committed \code{comparator.json} omits \code{external_kernels}, injected \code{con-ron --jobs=2 --verified} (\code{v4.37.0-rc2}, binary SHA-256 \code{ef7244959fe53aa8...}) into a temporary configuration, and ran \code{lake comparator} inside Linux \code{bubblewrap} namespaces (185.98~s total, sampled tree peak RSS 7,459,116~KiB). Both \code{con-ron} (15.01~s, accepting 68,366 exported declarations) and Lean's default kernel (108.07~s) accepted the identical exported \code{Solution} file (SHA-256 \code{28dfe1c563a42ca0...}; full digest recorded in \code{docs/Verification.md}). Total verification time was 1,028.99~s (1,050~s including checkout and dependency copy), with sampled tree peak RSS 7,478,824~KiB (\(\approx 7.13\)~GiB).
\end{enumerate}
Standalone packaging updated only English documentation, release metadata, packaging scripts, and four single-line theorem docstrings in \code{Challenge.lean} and \code{Solution.lean}; every non-comment Lean token across all 405 \code{.lean} files remains byte-for-byte identical to the Linux-verified build, enforced by the offline manifest check \code{python3 -B scripts/check.py --manifest} with invariant non-comment Lean SHA-256 and current 421-input manifest SHA-256
\[
\begin{gathered}
  \text{\small\code{9bc8282e04a3219a0a4aa284f4532a6ce88ae9a13eb9c463f859c48b11a5fd15}},\\
  \text{\small\code{3c12a8828d8f12aba3f6e4c74602c42c533912d6a7babcbb101c95f8ce5f5b9c}}.
\end{gathered}
\]

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The timings and kernel replay above reflect local self-assessment on a dedicated \code{x86_64} Linux verification host rather than hosted registry execution or independent peer review. The English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}